\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Dd}{\mathbb{D}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\Sm}{\mathcal{S}}
\newcommand{\Tr}{\mathcal{T}}
\newcommand{\Oh}{\widehat\Omega}
\newcommand{\cc}{\mathsf{c}}
\newcommand{\sfl}{\mathbf{l}}
\newcommand{\sfr}{\mathbf{r}}
\newcommand{\sfU}{\mathsf{U}}
\newcommand{\sfV}{\mathsf{V}}
\newcommand{\sfM}{\mathsf{M}}
\newcommand{\sfZ}{\mathsf{Z}}
\newcommand{\sfL}{\mathsf{L}}
\newcommand{\wid}{\mathsf{w}}
\newcommand{\gst}{g_{*}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\newcommand{\zenododoi}{10.5281/zenodo.25685098}
\setlist{itemsep=2pt,topsep=4pt}

\title{Landau's constant is at least $0.5395$}
\author{Junhui Choi\thanks{Independent researcher. The proof, the certificates, the programs and the text were produced by the AI system Claude Opus 5.6 (Anthropic); see Section~\ref{sec:ai} for who did what. The certificates and the programs are available at \href{https://doi.org/\zenododoi}{doi:\zenododoi}.}}
\date{27 December 2026 \quad (version 1, not peer reviewed)}

\hypersetup{pdfauthor={Junhui Choi},pdftitle={Landau's constant is at least 0.5395}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
For a holomorphic function $f$ on the unit disc with $f'(0)=1$, let $L_f$ be the supremum of the radii of the discs contained in the image of $f$. Landau's constant $L$ is the infimum of $L_f$ over all these functions. The paper gives a computer-assisted proof that $L\ge0.5395$. The largest other lower bound found in a literature search on 27 December 2026 is $0.526$, in two different repositories. Both of these results date from December 2026, and neither has been refereed. The upper bound $0.543258\ldots$ of Rademacher (1943) is conjectured to be the exact value. We also show that $L_f>0.5433$ if the image of $f$ is bounded and a certain triangle, whose vertices are omitted values of $f$ around a point of minimal hyperbolic density, is not acute and has no angle smaller than $1/4$. The proof compares the hyperbolic metric of a plane domain with metrics of curvature $-1$ that are given by explicit holomorphic functions near three or four omitted points. A Delaunay triangulation of a set of omitted points reduces the problem to five families of configurations with two or four parameters. The parameter boxes are divided into finitely many cells, and the inequalities for the cells are verified rigorously by two programs that were written separately. One of them uses only integer arithmetic. The proof, the certificates, the programs and the text were produced by an AI system, Claude Opus 5.6, in a project initiated and directed by the author, who has no mathematical training beyond school level and has not checked the mathematical argument. The result has not been peer reviewed. Some elementary parts of the proof have been checked in Lean~4; the proof as a whole has not been formalized.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $\Dd$ be the open unit disc. For a holomorphic function $f$ on $\Dd$ with $f'(0)=1$, let $L_f$ be the supremum of the radii of the open discs that are contained in $f(\Dd)$. Landau's constant~\cite{Landau} is
\[
L=\inf\{L_f:\ f\text{ holomorphic on }\Dd,\ f'(0)=1\}.
\]

\begin{theorem}\label{thm:main}
$L\ge\frac{1079}{2000}=0.5395$.
\end{theorem}

Rademacher~\cite{Rad} proved that
\begin{equation}\label{eq:rad}
L\le\frac{\Gamma(1/3)\,\Gamma(5/6)}{\Gamma(1/6)}=0.5432589653\ldots
\end{equation}
and conjectured that this is the exact value. According to a remark of Rademacher, Robinson had found the same upper bound in 1937 without publishing it (see \cite[Section~1]{Fau}). Table~\ref{tab:bounds} lists lower bounds. The value $\frac12$ is due to Ahlfors~\cite{Ahl}. The locally univalent Bloch constant is a lower bound for $L$. That it is larger than $\frac12$ was stated by Pommerenke~\cite{Pom}. Yamada~\cite[Theorem~9]{Yam} disproved an inequality of that paper (see also \cite[Section~1]{Fau}), but the statement also follows from a distortion theorem of Liu and Minda (see \cite[Section~1]{Wik}). Small explicit improvements are due to Yanagihara~\cite{Yan} and to Chen and Shiba~\cite{CS}. Wikstr\"om~\cite{Wik} was the first to change the second decimal place. The table contains ten further bounds from December 2026.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
lower bound & author & date & status \\ \midrule
$1/2$ & Ahlfors~\cite{Ahl} & 1938 & published \\
$1/2+2\cdot10^{-8}$ & Chen and Shiba~\cite{CS} & 2004 & published \\
$0.51$ & Wikstr\"om~\cite{Wik} & 19 September 2026 & preprint \\
$0.51025$ & truth-mines~\cite{TM} & 3 December 2026 & repository \\
$0.51525$ & Uyar~\cite{Uya} & 5 December 2026 & preprint \\
$0.516176$ & Ma~\cite{Ma} & 5 December 2026 & preprint \\
$0.5162$ & Gu~\cite{Gu} & 14 December 2026 & repository \\
$0.5210$ & Kawane~\cite{Kaw} & 15 December 2026 & preprint \\
$0.5220$ & Wright~\cite{Wri} & 16 December 2026 & repository \\
$0.526$ & Fonterwastaken~\cite{FW} & 16 December 2026 & repository \\
$0.5230$ & Tiruviluamala~\cite{TirB} & 18 December 2026 & repository \\
$0.5253$ & Tiruviluamala~\cite{Tir} & 20 December 2026 & repository \\
$0.5260$ & Coleman~\cite{Col} & 27 December 2026 & repository \\ \midrule
$0.5395$ & this paper & 27 December 2026 & preprint \\ \bottomrule
\end{tabular}
\caption{Lower bounds for Landau's constant. The bounds of 2026 are computer-assisted and have not been refereed. We have not verified the bounds of other authors. Most of them are listed in the table~\cite{OP} of optimization constants; the bounds of \cite{TM}, \cite{Uya}, \cite{Ma} and \cite{FW} are not.}\label{tab:bounds}
\end{table}

The second result concerns the conjecture of Rademacher. Suppose that $f$ is holomorphic on $\Dd$, that $f'(0)=1$ and that $f(\Dd)$ is bounded. Let $E_0=\C\setminus f(\Dd)$. The hyperbolic density of $f(\Dd)$ tends to $\infty$ at the boundary (see the proof of Lemma~\ref{lem:norm}), so it attains its minimum. We call a point where this happens a \emph{point of minimal density}.

\begin{theorem}\label{thm:obt}
Let $f$ be as above and let $w_0$ be a point of minimal density. Let $T$ be a triangle with vertices in $E_0$ that contains $w_0$ in its interior or on its boundary, is not acute, and whose angles are all at least $\frac14$. Then the radius of the circumscribed circle of $T$ is greater than $0.5433$.
\end{theorem}

Angles are always measured in radians; $\frac14$ is about $14.32^\circ$. In Section~\ref{sec:obt} we show how such triangles arise. For every $f$ with bounded image the point $w_0$ lies in a triangle (or, in degenerate cases, in a segment) with vertices in $E_0$ whose open circumscribed disc is contained in $f(\Dd)$. We call these triangles the \emph{central triangles} of $f$.

\begin{corollary}\label{cor:obt}
Suppose that $f(\Dd)$ is bounded and that some central triangle of $f$ is not acute and has no angle smaller than $\frac14$. Then $L_f>0.5433$.
\end{corollary}

The number $0.5433$ is larger than Rademacher's value~\eqref{eq:rad}. So if $f(\Dd)$ is bounded and $L_f$ is at most Rademacher's value, for example if $f$ is a counterexample to the conjecture, then every central triangle of $f$ is acute or has an angle smaller than $\frac14$. For the function that belongs to~\eqref{eq:rad}, the universal covering of the complement of the vertices of a tiling by equilateral triangles, the relevant triangles are equilateral. The conjecture itself remains open.

\paragraph{Outline of the proof.} Suppose that $L<R/2$ with $R=1.079$. After a normalization there is a bounded domain $\Omega$ whose hyperbolic density has the minimum $1$ at the origin, and every disc of radius $R$ meets the complement of $\Omega$ (Section~\ref{sec:norm}). We consider a Delaunay triangulation of a locally finite set of omitted points. If the triangle that contains the origin is not too thin, we bound the density from below, using only its three vertices, by explicit metrics of curvature $-1$ on several overlapping polygons (Section~\ref{sec:pieces}). This leads to a contradiction, because the density has a minimum at the origin (Section~\ref{sec:grad}). If the triangle is thin, we attach neighbouring triangles until we have a strip between two sides that is sufficiently wide, or a triangle that is not thin (Section~\ref{sec:chain}). Then the same argument is applied to four omitted points. In this way we obtain five families of configurations of three or four points. Their parameters fill boxes of dimension two or four. These boxes are divided into cells, and for every cell the metrics are given by a certificate (Sections~\ref{sec:cells}, \ref{sec:transfer} and~\ref{sec:proof}).

The following statements are verified by computer: the inequalities (Z1)--(Z12) between constants in Section~\ref{sec:const}, the inequalities for the table in Lemma~\ref{lem:grad}, and the statements (K) in Section~\ref{sec:proof} and (K$_2$) in Section~\ref{sec:obt} about the certificates. All other parts of the proof are written out below. The programs are described in Section~\ref{sec:prog}.

\section{Notation and constants}\label{sec:const}

We write $D(c,r)$ for the open disc with centre $c$ and radius $r$. For $0<d\le1$ let
\[
s(d)=-\log\bigl(d\,(1-\log d)\bigr).
\]
The derivative of $d(1-\log d)$ is $-\log d\ge0$, so $s$ is decreasing, $s(1)=0$, and $s(d)\to\infty$ for $d\to0$.

Let $\Omega$ be a domain whose complement contains at least two points. Its hyperbolic density $\rho_\Omega$ is defined by $\rho_\Omega(f(z))\,|f'(z)|=2/(1-|z|^2)$, where $f:\Dd\to\Omega$ is a universal covering map. The curvature is $-1$, that is, $\Delta\log\rho_\Omega=\rho_\Omega^2$. If $\Omega\subset\Omega^*$, then $\rho_\Omega\ge\rho_{\Omega^*}$. The density of the punctured disc $\{0<|w-p|<A\}$ is $1/\bigl(|w-p|\log(A/|w-p|)\bigr)$. In particular, $s(|w-p|)$ is the logarithm of this density for $A=\ee$.

The proof uses nine constants. Their values are contained in the header of the certificate.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
symbol & value & meaning \\ \midrule
$R$ & $1079/1000$ & bound for the radii of the discs that contain no omitted point \\
$C$ & $7/40$ & a triangle is called thin if its smallest angle is less than $C$ \\
$C_0$ & $1/4$ & a triangle is called fat if its smallest angle is at least $C_0$ \\
$g_1,\ g_2$ & $1/20,\ 1/50$ & thresholds for the smaller gap of a strip \\
$b_1,\ b_2$ & $3/10,\ 57/100$ & thresholds for the larger gap of a strip \\
$g'$ & $1/50$ & lower bound for the distance of the vertex $\sfM$ in Lemma~\ref{lem:chain} from $\sfV$ and $\sfZ$ \\
$H_2$ & $27/50$ & upper bound for the thickness of a strip \\ \bottomrule
\end{tabular}
\end{center}
From these we define $b_3=6g_2=3/25$, $c=2R\sin C$, $c_0=2R\sin C_0$, $Y_0=c_0+2g'$,
\[
d(h)=\sqrt{1-h^2},\qquad \sigma(h)=1-\frac{d(h)}{2R},\qquad F(h)=\bigl(2R-d(h)\bigr)^2+h^2,
\]
and $z_0=\sqrt{1-c_0^2/4}$, $H_0=\bigl(1-\frac{z_0}{2R}\bigr)c_0$, $\nu_0=d(H_0)/R$. We start with $h=H_2/2$, $H=H_2$ and repeat the following step twelve times:
\begin{gather*}
s'=\frac{H}{d(H)},\qquad k'=\sqrt{1-s'^2},\\
J=\max\bigl(b_3,\ g_1+\sigma(h)(b_1-g_1),\ g_2+\sigma(h)(Y_0-g_2)\bigr),\\
h\leftarrow\min\Bigl(h,\frac{J}{1+k'}\Bigr),\qquad H\leftarrow\min\bigl(H,\,J+h(1-k')\bigr).
\end{gather*}
Let $\bar h$, $\bar H$ be the final values of $h$, $H$, and let $\bar s$, $\bar k$ be the values of $s'$, $k'$ in the last step. Finally let
\[
\bar d=d(\bar h),\quad \Delta_c=\sigma(\bar h)\,c,\quad \bar\phi=\frac{\bar h}{\bar d},\quad \nu=\frac{\bar d}{R},\quad h_e=\max(\bar H,\bar h+\Delta_c),\quad \bar m=\frac{R}{d(H_2)}.
\]
Approximate values are $\bar h=0.1657$, $\bar H=0.3313$, $\Delta_c=0.2040$, $\bar s=0.3512$, $\bar k=0.9363$, $c=0.3757$, $c_0=0.5339$, $Y_0=0.5739$, $h_e=0.3697$ and $\bar m=1.2820$. The following inequalities are verified by the programs.
\begin{itemize}[leftmargin=3.2em]
\item[(Z1)] $0<g_2<g_1<b_3<b_1<b_2\le Y_0$, $C<C_0<\frac12$, $g_1+c<Y_0$, $b_3+c<Y_0$, $b_1<g_2+c$, $H_2<0.7$.
\item[(Z2)] $\bar H+\Delta_c<H_2$, $H_0<H_2$, $H_0\le h_e$.
\item[(Z3)] $2\bar d>1.97>c_0$, $\bar h\le0.1665$.
\item[(Z4)] $\cos(\bar\phi+C)>c$, $z_0\cos C_0>c_0$.
\item[(Z5)] $\bar\phi<2C$.
\item[(Z6)] $\bar s/\bar k+C<1$.
\item[(Z7)] Let $\bar q=\min\bigl(\bar d(\nu\cos C-\sqrt{1-\nu^2}\sin C),\ \bar d\nu-\bar h\sqrt{1-\nu^2}\bigr)$. Then $\bar q\ge0.8$ and $4\bar q^2\ge F(\bar h)F(\bar h+\Delta_c)$.
\item[(Z8)] $z_0\nu_0\ge0.8$, $2z_0\nu_0\ge F(H_0)$.
\item[(Z9)] $201\sqrt{1-g_2^2/4}\ge200$.
\item[(Z10)] $\sqrt{1-(Y_0+c)^2/4}\ge0.8$, $2\arcsin\bigl((Y_0+c)/2\bigr)<1$.
\item[(Z11)] $d(h_e+b_3)\ge0.38\,(2R+b_3)$.
\item[(Z12)] $\bar m<1.3$, $(g_2+c)\bar m<\ee^{0.8}$, $Y_0\bar m<1$, $(b_1+c)\bar m<1$, $\ee^{-4}<g_2$, $\ee^{-3}<g_1$, $\ee^{-4}<g'$, $2.5\,(Y_0+c)\bar m<\ee^{3/2}$, and $(1+\bar k)\wid>\ee^{-24/5}$ for the smallest width $\wid$ of a leaf of family~A in the certificate.
\end{itemize}
Some further elementary inequalities between these numbers are used below without comment, for example $\sigma(h)\ge\frac12$. They follow from the definitions or from this list, and the program \texttt{constants\_check.py} verifies them as well.

\section{Normalization}\label{sec:norm}

\begin{lemma}\label{lem:norm}
Suppose that $L<R/2$. Then there is a bounded domain $\Omega\ni0$ such that the following holds for $E=\C\setminus\Omega$ and $u=\log\rho_\Omega$.
\begin{enumerate}[label=(\arabic*)]
\item $\Delta u=\ee^{2u}$ and $u\ge0=u(0)$.
\item There are $R_1<R$ and a locally finite set $E'\subset E$ such that every point of the plane has distance at most $R_1$ from $E'$.
\item If $p\in E$, $w\in\Omega$ and $|w-p|\le1$, then $u(w)\ge s(|w-p|)$. In particular $|p|\ge1$ for all $p\in E$.
\item If $w\to\zeta\in\partial\Omega$, then $u(w)\to\infty$. For $p\in E\cap\partial\Omega$ we have $\liminf_{w\to p}\bigl(u(w)-s(|w-p|)\bigr)\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $f$ with $L_f<R/2$. If $f(z)$ is replaced by $f(tz)/t$ with $t<1$, then $L_f$ increases at most by the factor $1/t$. So we may assume that $f$ is holomorphic in a neighbourhood of the closed disc. Then $\Omega_0=f(\Dd)$ is a bounded domain, and all discs in $\Omega_0$ have radius at most $L_f$. The Schwarz--Pick inequality gives $\rho_{\Omega_0}(f(0))=\rho_{\Omega_0}(f(0))|f'(0)|\le2$. Since $\Omega_0$ is bounded, $\rho_{\Omega_0}\to\infty$ at the boundary (see the proof of (4)), so $\rho_{\Omega_0}$ attains its minimum $\tau\le2$ at some point $w_0$. Let $\Omega=\tau(\Omega_0-w_0)$. Then $\rho_\Omega(w)=\rho_{\Omega_0}(w_0+w/\tau)/\tau\ge1=\rho_\Omega(0)$. This is (1). Let $r_\Omega$ be the supremum of the radii of the discs in $\Omega$. Then $r_\Omega\le\tau L_f\le2L_f<R$.

(2) Let $\varepsilon=(R-r_\Omega)/2$ and let $E'\subset E$ be a maximal set of points with mutual distances at least $\varepsilon$. For every point $a$ of the plane we have $\dist(a,E)\le r_\Omega$, because otherwise $\Omega$ would contain a disc with a radius larger than $r_\Omega$. Since $E$ is closed, there is $p\in E$ with $|a-p|\le r_\Omega$, and by maximality there is $p'\in E'$ with $|p-p'|<\varepsilon$. So $R_1=r_\Omega+\varepsilon<R$ has the required property.

(4) Since $\Omega$ is bounded, for every $\zeta\in\partial\Omega$ there is $A$ such that $\Omega\subset\{0<|w-\zeta|<A\}$. Therefore $u(w)\ge-\log\bigl(|w-\zeta|\log(A/|w-\zeta|)\bigr)$, and the right-hand side tends to $\infty$ for $w\to\zeta$. For $\zeta=p$ and $d=|w-p|\to0$ we obtain $u-s\ge\log\bigl((1-\log d)/(\log A-\log d)\bigr)\to0$.

(3) On $G=\Omega\cap D(p,1)$ the function $v(w)=s(|w-p|)$ satisfies $\Delta v=\ee^{2v}$. At every point of $\partial G$ the upper limit of $v-u$ is at most $0$: where $|w-p|=1$ we have $v=0\le u$, at the points of $\partial\Omega$ other than $p$ we have $u\to\infty$, and at $p$ we use (4). If $\sup_G(v-u)>0$, this supremum is attained at a point of $G$, where $0\ge\Delta(v-u)=\ee^{2v}-\ee^{2u}>0$. This is a contradiction. Since $u(0)=0$ and $s(d)>0$ for $d<1$, we have $|p|\ge1$.
\end{proof}

The method of (1), (3) and (4) is due to Ahlfors~\cite{Ahl}; in this form the statements are due to Gu~\cite{Gu}, see Section~\ref{sec:prior}.

From now on we assume that $L<R/2$ and derive a contradiction. The symbols $\Omega,E,E',u$ have the meaning of Lemma~\ref{lem:norm}.

\section{Comparison with several pieces}\label{sec:pieces}

Let $\zeta_1,\dots,\zeta_n\in E'$ (they need not be distinct), and let $\Sm$ be a similarity of the plane with scale $\lambda\ge1$, which may reverse the orientation. Let $p_k=\Sm(\zeta_k)$, $x=\Sm(0)$, $\Oh=\Sm(\Omega)$ and $U=u\circ\Sm^{-1}$. The points $p_k$ are called \emph{holes}. Then
\begin{itemize}
\item $\Delta U=\lambda^{-2}\ee^{2U}\le\ee^{2U}$ and $U\ge0=U(x)$;
\item if $W\in\Oh$ and $|W-p_k|\le1$, then $U(W)\ge s(|W-p_k|/\lambda)\ge s(|W-p_k|)$;
\item $|x-p_k|=\lambda|\zeta_k|\ge\lambda$.
\end{itemize}

\paragraph{Pieces.} The \emph{central piece} consists of an open polygon $D_0$ and a function $g$ that is holomorphic in a neighbourhood of the closed polygon $\overline D_0$. We put
\[
v_0=\log|2g'|-\log(1-|g|^2).
\]
A \emph{hole piece} for the hole $p_k$ consists of an open polygon $D_k$ that contains $p_k$ and a function $q$, holomorphic in a neighbourhood of $\overline D_k$ and depending on $k$. With $X=W-p_k$ we put
\[
v_k=\log\Bigl|\frac1X+q'(X)\Bigr|-\log\bigl(1-\log|X|-\Real q(X)\bigr).
\]
In both cases we write $v_i=\log|f_i|-\log M_i$, that is, $f_0=2g'$, $M_0=1-|g|^2$, $f_k=1/X+q'$ and $M_k=1-\log|X|-\Real q$, and $v_i=-\infty$ where $f_i=0$. There is one central piece, and there is at most one hole piece for every hole. There may be holes without a piece.

\begin{lemma}\label{lem:pieces}
Suppose that for all pieces $M_i>0$ on $\partial D_i$ and that at every point $W$ of $\partial D_i$
\begin{equation*}
\text{\rm(B)}\qquad
\begin{aligned}
v_i(W)\le\max\bigl\{\,0;\ \ &s(|W-p_k|)\ \text{ for all $k$ with $|W-p_k|\le1$};\\
&v_j(W)\ \text{ for all $j\ne i$ with $W\in D_j$}\,\bigr\}.
\end{aligned}
\end{equation*}
Then $v_i\le U$ on $D_i\cap\Oh$ for all $i$.
\end{lemma}

\begin{proof}
First, $M_i>0$ on all of $D_i$. For the central piece this follows from the maximum principle, since $|g|<1$ on the boundary. For a hole piece it follows from the minimum principle, since $M_k$ is harmonic in $D_k\setminus\{p_k\}$ and tends to $+\infty$ at $p_k$. Hence $v_0$ is the logarithmic density of the pull-back of the hyperbolic metric under $g$, and $v_k$ is that of the pull-back of the metric $|dh|/(|h|\log(1/|h|))$ under $h(X)=X\ee^{q(X)-1}$, where $|h|<1$ is equivalent to $M_k>0$. So $\Delta v_i=\ee^{2v_i}$ where $v_i>-\infty$.

Let $m=\max_i\sup_{D_i\cap\Oh}(v_i-U)$ and suppose that $m>0$. The upper limit of $v_i-U$ at the boundary points of $\Oh$ is at most $0$. At $p_i$, if $i$ is a hole piece and $p_i$ is a boundary point of $\Oh$, this follows from
\[
v_i-s(|X|)=\log|1+Xq'|-\log\frac{M_i}{1-\log|X|}\to0
\]
and Lemma~\ref{lem:norm}(4). At the other boundary points $U\to\infty$, while $v_i$ is bounded from above. (A hole without a piece may lie in $D_i$. It is a boundary point of $\Oh$ or an exterior point, so this case is included.) Therefore $m$ is finite, and $v_i(W^*)-U(W^*)=m$ for some $i$ and some $W^*\in\overline D_i\cap\Oh$. If $W^*\in\partial D_i$, then the terms $0$ and $s$ on the right-hand side of (B) are at most $U(W^*)$, whereas $v_i(W^*)>U(W^*)$. So there is $j$ with $W^*\in D_j$ and $v_j(W^*)\ge v_i(W^*)$. Thus in all cases there is $j$ such that $W^*$ is an interior point of $D_j\cap\Oh$ and $v_j-U$ attains its maximum $m>0$ there; here we use that the polygons are open. Since $v_j(W^*)$ is finite, $0\ge\Delta(v_j-U)(W^*)=\ee^{2v_j}-\lambda^{-2}\ee^{2U}>0$, a contradiction.
\end{proof}

The proof remains valid if $p_i=p_j$ for some $i\ne j$, because it uses only the limit of every piece at its own hole and the condition (B).

\section{The gradient lemma}\label{sec:grad}

\begin{lemma}\label{lem:grad}
Let $(r,K)$ be one of the pairs in the following table.
\begin{center}\small
\begin{tabular}{@{}l*{10}{c}@{}}
\toprule
$r$ & $0.30$ & $0.35$ & $0.40$ & $0.45$ & $0.50$ & $0.55$ & $0.60$ & $0.65$ & $0.70$ & $0.75$ \\
$K$ & $6.93$ & $6.01$ & $5.33$ & $4.81$ & $4.40$ & $4.08$ & $3.83$ & $3.64$ & $3.50$ & $3.41$ \\ \bottomrule
\end{tabular}
\end{center}
Let $G$ be holomorphic on a disc $D(0,r_0)$ with $r_0>r$, let $|G|<1$ and $G'\ne0$ there, and let $V=\log|2G'|-\log(1-|G|^2)$. If $V\le u$ on $D(0,r)$, then
\[
V(0)+\frac{|\nabla V(0)|}{K}\le0 .
\]
\end{lemma}

\begin{proof}
(i) \emph{An upper bound for $u$.} Since $|p|\ge1$ for all $p\in E$, we have $\Dd\subset\Omega$. So there is a branch $G_0:\Dd\to\Dd$ of the inverse of a universal covering map with $G_0(0)=0$, $G_0'(0)=\frac12$, and
\[
u=\log|2G_0'|-\log(1-|G_0|^2),\qquad G_0'\ne0 .
\]
Since $u\ge0=u(0)$, we have $\nabla u(0)=0$, that is, $G_0''(0)=0$. If $G_0=\frac w2+c_3w^3+\cdots$, then $u=\Real(6c_3w^2)+\frac{|w|^2}4+O(|w|^3)\ge0$, so $|c_3|\le\frac1{24}$. The representation of $u$ by $G_0$, the relation $G_0''(0)=0$ and this bound are due to Gu~\cite{Gu}. By the Schwarz lemma $F_0=G_0/w$ satisfies $|F_0|\le1$, $F_0(0)=\frac12$ and
\[
\frac{F_0-\frac12}{1-\frac12F_0}=w^2\widetilde P(w),\qquad |\widetilde P|\le1,\qquad |\widetilde P(0)|=\tfrac43|c_3|\le\tfrac1{18}.
\]
So $|\widetilde P|\le P(\varrho)=(\varrho+\frac1{18})/(1+\frac{\varrho}{18})$ for $|w|=\varrho$, and
\begin{equation}\label{eq:fbar}
|G_0(w)|\le\bar f(\varrho)=\varrho\,\frac{\frac12+\varrho^2P(\varrho)}{1+\frac12\varrho^2P(\varrho)} .
\end{equation}
The function $\mathsf h=\log 2G_0'$ satisfies $\mathsf h(0)=\mathsf h'(0)=0$ and $\mathsf h=6c_3w^2+\cdots$. Let $0<r_1<1$ and $\Lambda=-\log(1-\bar f(r_1)^2)$. For $|w|<r_1$ we have $\Real\mathsf h=u+\log(1-|G_0|^2)\ge-\Lambda$. As in the proof of the inequality of Borel and Carath\'eodory we write $(\mathsf h+\Lambda)/\Lambda=(1+\omega)/(1-\omega)$. Then $\omega=(w/r_1)^2\kappa(w)$ with $|\kappa|\le1$ and $|\kappa(0)|=3|c_3|r_1^2/\Lambda\le r_1^2/(8\Lambda)$. With $b=\min(1,r_1^2/(8\Lambda))$ and $t=\varrho/r_1$ we get $|\omega|\le\bar\omega=t^2(t+b)/(1+bt)$ and $\Real\mathsf h\le2\Lambda\bar\omega/(1-\bar\omega)$. Therefore, for $|w|=\varrho<r_1$,
\begin{equation}\label{eq:ubar}
u(w)\le\bar u(\varrho;r_1)=\frac{2\Lambda\bar\omega}{1-\bar\omega}-\log\bigl(1-\bar f(\varrho)^2\bigr),
\end{equation}
and $\bar u$ is increasing in $\varrho$. Moreover $\Dd\subset\Omega$ implies $u(w)\le\log\frac2{1-\varrho^2}$, which is also increasing in $\varrho$.

(ii) \emph{Green's identity.} Let $\phi=u-V$. Since $r<r_0$ and $r<1$, this function is smooth in a neighbourhood of the closed disc $\overline{D(0,r)}$. On the closed disc $\phi\ge0$, and $\Delta\phi=\ee^{2u}-\ee^{2V}=c_\phi\,\phi$ with $0\le c_\phi\le2\ee^{2u}\le\bar c(\varrho)$. Here $\bar c$ is a step function with
\[
\bar c(\varrho)\ge\min\Bigl(2\ee^{2\bar u(\varrho;r_1)},\ \frac8{(1-\varrho^2)^2}\Bigr).
\]
It is constant on each of finitely many intervals of equal length that divide $[0,r]$. The file \texttt{klemma.json} contains, for every interval, the value of $\bar c$ and either the number $r_1$ or a mark that the second bound is used. For a unit vector $\mathbf v$ and the angle $\theta$ measured from $\mathbf v$ let $\psi=\cA(\varrho)-\cB(\varrho)\cos\theta$, where, with $\ell=\log(\varrho/r)$,
\begin{align*}
\cA&=-K\ell-\ell\,(a_1\varrho^2+a_2\varrho^4+a_3\varrho^6)+\sum_{i=1}^8q_i(\varrho^i-r^i),\\
\cB&=\frac1\varrho-\frac{\varrho}{r^2}+\ell\,(p_1\varrho+p_2\varrho^3+p_3\varrho^5)+\sum_{i=2}^5s_i\bigl(\varrho^{2i-1}-\varrho\,r^{2i-2}\bigr).
\end{align*}
The rational coefficients $a_i,q_i,p_i,s_i$ are contained in \texttt{klemma.json}. We have $\cA(r)=\cB(r)=0$. Green's identity on $\{\varepsilon<|w|<r\}$ gives for $\varepsilon\to0$
\begin{equation}\label{eq:green}
2\pi\bigl(K\phi(0)-\partial_{\mathbf v}\phi(0)\bigr)=-\oint_{|w|=r}\phi\,\partial_\nu\psi+\int_{D(0,r)}\phi\,(\Delta\psi-c_\phi\psi),
\end{equation}
where $\partial_\nu$ is the outer normal derivative. Let $\mathsf L\cA=\cA''+\cA'/\varrho$ and $\mathsf L\cB=\cB''+\cB'/\varrho-\cB/\varrho^2$. The right-hand side of~\eqref{eq:green} is nonnegative if for $0<\varrho\le r$
\begin{enumerate}
\item $\mathsf L\cA+\mathsf L\cB\ge\bar c\,(\cA+\cB)$ and $\mathsf L\cA+\mathsf L\cB\ge0$,
\item $\mathsf L\cA-\mathsf L\cB\ge\bar c\,(\cA-\cB)$ and $\mathsf L\cA-\mathsf L\cB\ge0$,
\item $-\cA'(r)\ge|\cB'(r)|$.
\end{enumerate}
Indeed, $\Delta\psi-c_\phi\psi$ is affine in $c_\phi\in[0,\bar c]$ and in $\cos\theta\in[-1,1]$, so it suffices to consider the four corners. These inequalities and the inequality for $\bar c$ are verified in interval arithmetic by the program \texttt{klemma\_check.py}, which uses only integers, and independently by the program \texttt{klemma\_check2.py}. So $\partial_{\mathbf v}\phi(0)\le K\phi(0)$ for all directions $\mathbf v$. Since $\nabla u(0)=0$ and $u(0)=0$, we have $|\nabla V(0)|=|\nabla\phi(0)|\le K\phi(0)=-KV(0)$.
\end{proof}

The condition $G'\ne0$ is necessary. If $G'$ has a zero $z$ near $0$, then $|\nabla V(0)|\approx1/|z|$ and $-V(0)\approx\log(1/|z|)$, so the conclusion is false.

\section{Cells}\label{sec:cells}

A cell of the certificate describes a set of configurations of holes by a box $[-1,1]^d\ni\eta$, where $d=2$ or $d=4$, together with a set of pieces for each configuration. The $\mu$-th coordinate of the configuration is an affine function of $\eta_\mu$ alone, so that $[-1,1]^d$ is mapped onto a box (see Section~\ref{sec:format}).

\paragraph{The holes $p_k(\eta)$.} There are five families, see Figure~\ref{fig:fam}.
\begin{itemize}
\item \emph{Family A} ($d=2$, three holes, coordinates $(\beta,\gamma)$): the triangle that is inscribed in the circle with centre $0$ and radius $R$ and has the angles $\beta/2$ at $p_1$ and $\gamma/2$ at $p_2$, namely $p_0=R\ee^{-\ii\chi}$, $p_1=R\ee^{\ii(\gamma-\chi)}$, $p_2=R\ee^{-\ii(\beta+\chi)}$. Here $\chi=\frac13\bigl((\gamma-\gamma_c)-(\beta-\beta_c)\bigr)$, and $(\beta_c,\gamma_c)$ is the centre of the box. Let $e=[p_1,p_2]$.
\item \emph{Family Q} ($d=4$, four holes, coordinates $(\beta,\gamma,a,\theta)$): the three points of family A and $q=p_3=p_2+n\,\ee^{a+\ii\theta}$, where $n=-\ee^{\ii((\gamma-\beta)/2-\chi)}$ is the unit vector that is perpendicular to $e$ and points away from $p_0$.
\item \emph{Family S} ($d=4$, coordinates $(a,\theta,b,\varphi)$): $p_0=-R$, $p_1=R$, $p_2=p_0+\ii\,\ee^{a+\ii\theta}$, $p_3=p_1+\ii\,\ee^{b+\ii\varphi}$.
\item \emph{Family M} ($d=4$, coordinates $(a,\theta,b,\varphi)$): $p_0=-R$, $p_1=R$, $p_2=p_1+\ii\,\ee^{a+\ii\theta}$, $p_3=p_2+\ii\,\ee^{b+\ii\varphi}$.
\item \emph{Family N} ($d=4$, coordinates $(a,\theta,b,\varphi)$): $p_0=-R$, $p_2=R$, $p_1=p_2-\ii\,\ee^{a+\ii\theta}$, $p_3=p_2+\ii\,\ee^{b+\ii\varphi}$.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.12,every node/.style={font=\scriptsize,inner sep=1.6pt}]
\begin{scope}
\draw[gray,densely dotted] (0,0) circle (1.079);
\coordinate (p0) at (0:1.079); \coordinate (p1) at (112:1.079); \coordinate (p2) at (-124:1.079);
\draw (p0)--(p1)--(p2)--cycle;
\foreach \p/\q/\t in {p0/right/$p_0$,p1/above/$p_1$,p2/below/$p_2$}{\fill (\p) circle (1.2pt); \node[\q] at (\p) {\t};}
\draw (0.02,0.02)+(-.05,-.05)--+(.05,.05) (0.02,0.02)+(-.05,.05)--+(.05,-.05); \node[right] at (0.05,0.04) {$x$};
\node at (0,-1.45) {A};
\end{scope}
\begin{scope}[shift={(2.95,0)}]
\draw[gray,densely dotted] (0,0) circle (1.079);
\coordinate (p0) at (0:1.079); \coordinate (p1) at (30:1.079); \coordinate (p2) at (-146:1.079); \coordinate (q) at (-1.107,-.265);
\draw (p0)--(p1)--(p2)--cycle; \draw[dashed] (p2)--(q);
\foreach \p/\q/\t in {p0/below right/$p_0$,p1/above right/$p_1$,p2/below left/$p_2$,q/above left/$q$}{\fill (\p) circle (1.2pt); \node[\q] at (\p) {\t};}
\draw (-0.05,0.13)+(-.05,-.05)--+(.05,.05) (-0.05,0.13)+(-.05,.05)--+(.05,-.05); \node[above] at (-0.05,0.17) {$x$};
\node at (0,-1.45) {Q};
\end{scope}
\begin{scope}[shift={(5.75,-.2)}]
\coordinate (p0) at (-1.079,0); \coordinate (p1) at (1.079,0); \coordinate (p2) at (-1.05,.12); \coordinate (p3) at (1.04,.46);
\draw (p0)--(p1) (p2)--(p3); \draw[dashed] (p0)--(p2) (p1)--(p3);
\foreach \p/\q/\t in {p0/below/$p_0$,p1/below/$p_1$,p2/above/$p_2$,p3/above/$p_3$}{\fill (\p) circle (1.2pt); \node[\q] at (\p) {\t};}
\draw (0.02,0.13)+(-.05,-.05)--+(.05,.05) (0.02,0.13)+(-.05,.05)--+(.05,-.05); \node[right] at (0.05,0.14) {$x$};
\node at (0,-1.25) {S};
\end{scope}
\begin{scope}[shift={(8.45,-.2)}]
\coordinate (p0) at (-1.079,0); \coordinate (p1) at (1.079,0); \coordinate (p2) at (1.08,.32); \coordinate (p3) at (.98,.65);
\draw (p0)--(p1) (p0)--(p3); \draw[dashed] (p0)--(p2) (p1)--(p2)--(p3);
\foreach \p/\q/\t in {p0/below/$\mathsf U$,p1/below/$\mathsf V$,p2/right/$\mathsf M$,p3/above/$\mathsf Z$}{\fill (\p) circle (1.2pt); \node[\q] at (\p) {\t};}
\draw (0,0.07)+(-.05,-.05)--+(.05,.05) (0,0.07)+(-.05,.05)--+(.05,-.05); \node[right] at (0.03,0.07) {$x$};
\node at (0,-1.25) {M};
\end{scope}
\begin{scope}[shift={(11.25,.05)}]
\coordinate (p0) at (-1.079,0); \coordinate (p2) at (1.079,0); \coordinate (p1) at (1.03,-.33); \coordinate (p3) at (1.03,.35);
\draw (p0)--(p1) (p0)--(p3); \draw[dashed] (p0)--(p2) (p1)--(p2)--(p3);
\foreach \p/\q/\t in {p0/below/$\mathsf U$,p1/below/$\mathsf V$,p2/right/$\mathsf M$,p3/above/$\mathsf Z$}{\fill (\p) circle (1.2pt); \node[\q] at (\p) {\t};}
\draw (0,0.07)+(-.05,-.05)--+(.05,.05) (0,0.07)+(-.05,.05)--+(.05,-.05); \node[right] at (0.03,0.07) {$x$};
\node at (0,-1.5) {N};
\end{scope}
\end{tikzpicture}
\caption{Examples of the five families. The dots are holes and $x$ is the image of the origin. Dotted circles are circumscribed circles; dashed segments are not sides that bound the strip or the triangle.}\label{fig:fam}
\end{figure}

\paragraph{The pieces.} For every piece the certificate contains the vertices of the polygon, poles $b_j$ and coefficients. Let $\delta_l(\eta)=p_l(\eta)-p_l(0)$. The vertices are affine functions of $\eta$, for the central piece in the fixed frame and for the piece of the hole $k$ in the frame with origin $p_k$. A pole is translated with the hole $o(j)$ that owns it: $b_j(\eta)=b_j+\delta_{o(j)}(\eta)$ for the central piece, and $b_j(\eta)=b_j+\delta_{o(j)}(\eta)-\delta_k(\eta)$ for the piece of the hole $k$. The coefficients $c_n(\eta)$ and $a_j(\eta)$ are polynomials of degree at most two in $\eta$. Let $\cc$ be the centre of the central piece, let $X=W-\cc$ for the central piece and $X=W-p_k$ for the piece of the hole $k$, and let $\varsigma>0$ be a scaling factor that is contained in the certificate. The functions are
\begin{equation}\label{eq:gq}
g=\sum_{n=1}^Nc_n\Bigl(\frac X\varsigma\Bigr)^n+\sum_j\frac{a_jX}{b_j-\cc-X},\qquad
q=\sum_{n=0}^Nc_n\Bigl(\frac X\varsigma\Bigr)^n+\sum_j\frac{a_jX}{b_j-X}.
\end{equation}
(The poles of the central piece are given in absolute coordinates, those of a hole piece relative to the hole. In this formula $c_0$ is a coefficient and not the constant $c_0$ of Section~\ref{sec:const}, and $q$ is a function and not the hole $q$ of family~Q.) These data were found by the method of least squares in floating-point arithmetic. How they were found is irrelevant for the proof.

\paragraph{Conditions.} The following conditions are verified for all $\eta\in[-1,1]^d$.
\begin{itemize}[leftmargin=3em]
\item[(C1)] Every polygon is star-shaped with respect to its centre ($\cc$ or $p_k$) and goes around it once: the cross products of consecutive vertices, relative to the centre, are positive, and for $\eta=0$ the winding number is $1$.
\item[(C2)] All poles lie outside the closed polygon.
\item[(C3)] At all points of all edges $M_i>0$ and (B) of Lemma~\ref{lem:pieces} holds.
\item[(C4)] $g'\ne0$ on $\partial D_0$, and for $\eta=0$ the winding number of $g'$ along $\partial D_0$ is $0$. (Hence $g'$ has no zeros in $D_0$ for any $\eta$.)
\item[(C5)] Let $x$ be a \emph{required position}, as defined below, and let $m(x)=\min_k|x-p_k|$ and $r=\dist(x,\partial D_0)/m(x)$. Then $x\in D_0$, and for every $t\in[1,m(x)]$ either the sum of the first two terms in~\eqref{eq:C5} is positive, or there is a number $r_i<r$ in the table of Lemma~\ref{lem:grad} such that with the corresponding constant $K$
\begin{equation}\label{eq:C5}
\log|2g'(x)|-\log\Bigl(1-\frac{|g(x)|^2}{t^2}\Bigr)+\frac1K\left|\,t\,\frac{g''(x)}{g'(x)}+\frac{2\,\overline{g(x)}\,g'(x)\,t}{t^2-|g(x)|^2}\right|>0.
\end{equation}
\end{itemize}

\paragraph{Required positions.} In all families $x\in[-1.44,1.44]^2$ and $|x-p_k|\ge1$ for all $k$. We write $m=m(x)$, and $\wid$ denotes the width, a number that belongs to the cell. The cross product is $u\times v=\Imag(\bar uv)$. The distance from $x$ to the line $pq$ is $|(p-x)\times(q-x)|/|p-q|$, and the cross product is positive if, seen from $x$, one turns counterclockwise from $p$ to $q$. The \emph{foot} of $x$ on a line is the foot of the perpendicular from $x$.
\begin{itemize}
\item \emph{Family A.}
\begin{itemize}[leftmargin=2.6em,itemsep=0pt,topsep=1pt]
\item[(A1)] $\beta,\gamma\ge2C$, $\beta\ge\gamma$, $\beta+\gamma\le\frac{4\pi}3$.
\item[(A2)] $x$ is not outside the sides $p_0p_1$ and $p_0p_2$, that is, these lines do not separate it from the triangle.
\item[(A3)] Either $x$ is on the same side of $e$ as $p_0$ (or on the line), $\gamma\ge2C_0$ and $2\beta+\gamma\le2\pi$; or $x$ is beyond $e$ (or on the line), $|e|\ge1.97$, the foot of $x$ lies in $e$ and the distance from $x$ to $e$ is at most $\wid m$.
\end{itemize}
\item \emph{Family Q.} Let $\gst=g_2$ if $|q-p_2|\ge b_1m$, $\gst=g_1$ if $b_3m\le|q-p_2|<b_1m$, and $\gst=b_3$ if $|q-p_2|<b_3m$.
\begin{itemize}[leftmargin=2.6em,itemsep=0pt,topsep=1pt]
\item[(Q1)] $\beta,\gamma\ge2C$, $|e|\ge1.97$, (A2), the foot of $x$ lies in $e$, and $x$ is beyond $e$ at a distance of at least $\wid m$ and at most $0.1665m$.
\item[(Q2)] $|q|\ge R$, $|q-p_2|\le Y_0m$, $|q-p_1|\le(2R+\gst)m$.
\item[(Q3)] $(q-x)\times(p_2-x)\ge0.8\,|q-p_2|$.
\item[(Q4)] The distance from $x$ to the line $p_1q$, taken positive on the side of $p_0$, is at least the distance from $x$ to $e$ minus $0.62\min(|q-p_2|,\gst m)$.
\end{itemize}
\item \emph{Family S.} Let $\ell_a=|p_2-p_0|$, $\ell_b=|p_3-p_1|$, $h_b=\Imag x$, and let $h_t$ be the distance from $x$ to the line $p_2p_3$.
\begin{itemize}[leftmargin=2.6em,itemsep=0pt,topsep=1pt]
\item[(S1)] $|\Real x|\le R$, $h_b\ge0$, $x$ is not on the left of the line $p_2\to p_3$ and its foot lies in $[p_2,p_3]$, $|p_3-p_2|\le2R$, $h_b+h_t\le H_2m$.
\item[(S2)] $\ell_a\le\ell_b$, and either $\ell_a\ge g_1$, $\ell_b\ge b_3$ or $\ell_a\ge g_2$, $\ell_b\ge b_1$.
\item[(S3)] Either $\ell_a\le(g_2+c)m$, $\ell_b\le Y_0m$ or $\ell_a\le g_1m$, $\ell_b\le(b_1+c)m$.
\item[(S4)] $(p_2-x)\times(p_0-x)\ge0.8\,\ell_a$ and $(p_1-x)\times(p_3-x)\ge0.8\,\ell_b$.
\end{itemize}
\item \emph{Families M and N.} Let $\sfU=p_0$, $\sfV=p_1$, $\sfM=p_2$, $\sfZ=p_3$, $\ell_a=|\sfM-\sfV|$, $\ell_b=|\sfZ-\sfM|$. Let $h_b$ be the distance from $x$ to the line $\sfU\sfV$, taken positive on the left of $\sfU\to\sfV$, and let $h_t$ be the distance from $x$ to the line $\sfU\sfZ$, taken positive on the right of $\sfU\to\sfZ$. Let $\tau_M=0.62g_2$ and $\tau_N=1.25g_2$.
\begin{itemize}[leftmargin=2.6em,itemsep=0pt,topsep=1pt]
\item[(M1)] $|\Real x|\le R$, $\ell_a,\ell_b\ge g'$, $b_2\le|\sfZ-\sfV|\le(Y_0+c)m$, $2\min(\ell_a,\ell_b)\ge|\sfZ-\sfV|-c_0m$.
\item[(M2)] For family M: $2\ell_a\le|\sfZ-\sfV|+c_0m$, $|\sfZ-\sfU|\le2R+g_2m$, $|\sfM-\sfU|\le2R+2.01g_2m$, $h_b\ge0$, $h_t\ge-\tau_Mm$, $h_b+h_t\le(H_2+\tau_M)m$. For family N: $\ell_a\le\ell_b$, $|\sfV-\sfU|,|\sfZ-\sfU|\le2R+2.01g_2m$, $h_b,h_t\ge-\tau_Nm$, $h_b+h_t\le(H_2+\tau_N)m$.
\item[(M3)] $(\sfV-x)\times(\sfM-x)\ge0.8\,\ell_a$ and $(\sfM-x)\times(\sfZ-x)\ge0.8\,\ell_b$.
\end{itemize}
\end{itemize}
The programs treat each of these conditions slightly more generously. So they verify (C5) on a set that contains all required positions. If a box contains no required position, no pieces are needed. Such a box is called an \emph{empty cell}. Cells and empty cells together are called \emph{leaves}.

\begin{proposition}\label{prop:cell}
Suppose that a cell satisfies (C1)--(C5). Then there are no $\zeta_k\in E'$ (one for every hole, not necessarily distinct), $\eta\in[-1,1]^d$ and similarity $\Sm$ with scale $\lambda\ge1$, possibly orientation-reversing, such that $\Sm(\zeta_k)=p_k(\eta)$ for all $k$ and $x=\Sm(0)$ is a required position. The same holds for an empty cell.
\end{proposition}

\begin{proof}
For an empty cell this is clear. Suppose that there are such data for a cell. By (C1)--(C3) and Lemma~\ref{lem:pieces}, $v_0\le U$ on $D_0\cap\Oh$. Since $|x-p_k|=\lambda|\zeta_k|\ge\lambda$, we have $1\le\lambda\le m(x)$. Let $G(w)=g(\Sm(w))/\lambda$, or the complex conjugate of this function if $\Sm$ reverses the orientation, and $V=\log|2G'|-\log(1-|G|^2)$. Since $|G'(w)|=|g'(\Sm(w))|$, we have with $W=\Sm(w)$
\[
V(w)=\log|2g'(W)|-\log\Bigl(1-\frac{|g(W)|^2}{\lambda^2}\Bigr)\le v_0(W)\le U(W)=u(w).
\]
The function $G$ is defined on $D(0,r)$, because $D(x,\lambda r)\subset D(x,m(x)r)\subset D_0$. Let $r_i<r$ be the number from the table that is used in (C5). Since $r_i<1$ and $\Dd\subset\Omega$, the inequality $V\le u$ holds on $D(0,r_i)$. By (C4) $G'\ne0$. The numbers $V(0)$ and $|\nabla V(0)|$ are the terms in~\eqref{eq:C5} for $t=\lambda$, so (C5) says that $V(0)+|\nabla V(0)|/K>0$ or $V(0)>0$. The first inequality contradicts Lemma~\ref{lem:grad}, and the second one contradicts $V(0)\le u(0)=0$.
\end{proof}

\section{The Delaunay triangulation and thin chains}\label{sec:chain}

The set $E'$ is locally finite, and every point has distance at most $R_1<R$ from $E'$. So the Delaunay decomposition of $E'$ is a locally finite decomposition of the whole plane. We divide its cells with more than three vertices by diagonals and obtain a triangulation $\Tr$. The open disc bounded by the circumscribed circle of a triangle of $\Tr$ contains no point of $E'$. So its radius equals the distance from its centre to $E'$ and is at most $R_1$. In particular, all sides are shorter than $2R$. Two different sides have at most an end point in common.

A triangle is called \emph{thin} if its smallest angle is less than $C$, and \emph{fat} if its smallest angle is at least $C_0$. Since $C<C_0$, there may be triangles that are neither thin nor fat. The shortest side is opposite to the smallest angle. So it is shorter than $2R\sin C=c$ if the triangle is thin, and shorter than $2R\sin C_0=c_0$ if the triangle is not fat. For a side $e$ let $h(e)$ be the distance from the origin to the line through $e$.

\paragraph{Strips.} We say that two sides $e=[\sfl,\sfr]$ and $e^*=[\sfl^*,\sfr^*]$ form a \emph{strip} if the following holds: the origin lies on the left of the line $\sfl\to\sfr$ or on it, and on the right of the line $\sfl^*\to\sfr^*$ or on it, but not on both lines; the feet of the perpendiculars from the origin to the two lines lie in $e$ and $e^*$; and the angle $\vartheta$ between the directions $\sfl\to\sfr$ and $\sfl^*\to\sfr^*$ satisfies $|\vartheta|<\frac\pi2$. We think of $e$ as the lower side and of $e^*$ as the upper side. The number $H=h(e)+h(e^*)$ is the \emph{thickness} of the strip, and $|\sfl-\sfl^*|$ and $|\sfr-\sfr^*|$ are its two \emph{gaps}. We denote the smaller gap by $a$ and the larger one by $b$.

Choose a triangle $T_0\in\Tr$ with $0\in T_0$.

\paragraph{The chain.} Suppose that $T_0$ is not fat. Let $\mathsf a,\mathsf b_1,\mathsf b_2$ be its vertices, with the smallest angle at $\mathsf a$. Then $|\mathsf b_1-\mathsf b_2|<c_0$. The first strip consists of the sides $[\mathsf a,\mathsf b_1]$ and $[\mathsf a,\mathsf b_2]$. Its gaps are $0$ and $|\mathsf b_1-\mathsf b_2|$. Now let a strip be given. We name its sides such that $h(e)\le h(e^*)$, after a reflection if necessary, and denote by $T$ the triangle of $\Tr$ that has the side $e$ and lies on the right of the line $\sfl\to\sfr$. (If the origin does not lie on $e$, this is the side of $e$ that does not contain the origin.) We apply the following rules in this order.
\begin{itemize}[leftmargin=3em]
\item[(S)] If $a\ge g_1$ and $b\ge b_3$, or if $a\ge g_2$ and $b\ge b_1$, the chain stops.
\item[(M)] If $a<g_2$ and $b\ge Y_0$, the chain stops.
\item[(F)] If $T$ is not thin, the chain stops.
\item[] Otherwise $T$ is thin, and its shortest side joins one end of $e=[\sfl,\sfr]$, say $\sfr$, to the third vertex $v$ of $T$. We replace $e$ by $[\sfl,v]$ and continue with the new pair of sides.
\end{itemize}
The successive right ends form a polygonal line $\sfr^*\to\cdots\to\sfr$, the right \emph{path}. At the beginning it is the segment between the two right ends of the first strip, or a single point. If $\sfr$ is replaced by $v$, the segment $[\sfr,v]$ is attached at this end. If $\sfr^*$ is replaced, a segment is attached at the other end. The left path is defined in the same way. The segment that comes from the first strip is shorter than $c_0$ and the others are shorter than $c$, so all segments are shorter than $c_0$. Every vertex of a path was an end point of a side of the strip at some time.

\begin{lemma}\label{lem:chain}
Suppose that $T_0$ is not fat.
\begin{enumerate}
\item All pairs of sides that occur in the chain are strips, and $H<H_2$. If the chain does not stop at a strip by (S) or (M), then $H\le\bar H$, $h(e)\le\bar h$, $|\sin\vartheta|\le\bar s$ and $(1+\bar k)h(e)\le b$. For all strips $h(e),h(e^*)\le h_e$.
\item The chain stops after finitely many steps.
\item Seen from the origin, the right path always turns in the same direction from $\sfr^*$ to $\sfr$, and the sine of the angle by which a segment of length $s$ turns is at least $s/2$. The same holds for the left path. Hence, if the two ends of a path have the distance $a\le g_2$, the length of this path is at most $2.01a$. Moreover, every line through two different vertices of the same path has distance at least $0.8$ from the origin.
\item If the chain does not stop at a strip by (S) or (M), then $b<b_3$, or $b_3\le b<b_1$ and $a<g_1$, or $b_1\le b<Y_0$ and $a<g_2$.
\item If the chain stops by (S), then either $a<g_2+c$ and $b<Y_0$, or $a<g_1$ and $b<b_1+c$. If the chain stops by (M), then $b<Y_0+c$. In this case let $\sfV$ be one of the two end points on the side of the larger gap, chosen arbitrarily, and let $\sfZ$ be the other one. Then the path on this side has a vertex $\sfM$ with
\[
g'\le\frac{b-c_0}2\le|\sfM-\sfV|<\frac{b+c_0}2,\qquad|\sfM-\sfZ|>\frac{b-c_0}2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The first strip.} We have $|\mathsf a|,|\mathsf b_1|,|\mathsf b_2|\ge1$. Write $0=\mathsf a+\mu(z-\mathsf a)$ with $z\in[\mathsf b_1,\mathsf b_2]$ and $0\le\mu\le1$. Then $|z|\ge\sqrt{1-c_0^2/4}=z_0$ and $\mu=1-|z|/|z-\mathsf a|<1-z_0/(2R)$. So
\[
H\le\mu|z-\mathsf b_1|+\mu|z-\mathsf b_2|=\mu|\mathsf b_1-\mathsf b_2|<H_0<H_2
\]
by (Z2). The feet lie in the sides: at the end $\mathsf a$, because the angle between $0$ and $\mathsf b_i$ seen from $\mathsf a$ is less than $C_0$; at the end $\mathsf b_i$, because with $\epsilon=(\mathsf a-\mathsf b_i)/|\mathsf a-\mathsf b_i|$ we have
\[
(0-\mathsf b_i)\cdot\epsilon=(1-\mu)(\mathsf a-z)\cdot\epsilon+(z-\mathsf b_i)\cdot\epsilon\ge|z|\cos C_0-c_0>0
\]
by (Z4). Moreover $|\vartheta|<C_0$.

\emph{The angle of a strip.} For every strip with $H<1$ we have $|\sin\vartheta|\le H/\sqrt{1-H^2}$. Indeed, if $\vartheta\ne0$, then the distance from the intersection of the two lines to each of the two feet is at most $H/|\sin\vartheta|$; for example, one of these distances is $(h(e^*)+h(e)\cos\vartheta)/|\sin\vartheta|$. The distance from a foot to the end points of its side is at least $\sqrt{1-H^2}$. So if $H/|\sin\vartheta|<\sqrt{1-H^2}$, the two sides would cross in interior points.

\emph{The thickness.} Let $\sfl+\xi(\sfr-\sfl)$ be the foot on $e$. Then $1-\sigma(h(e))\le\xi\le\sigma(h(e))$, because the distance from the foot to both ends of $e$ is at least $d(h(e))$ and $|e|<2R$. The point $\sfl^*+\xi(\sfr^*-\sfl^*)$ lies in $e^*$. The distance from the foot on $e$ to the line through $e^*$ is $h(e^*)+h(e)\cos\vartheta$. Therefore, with $\sigma=\sigma(h(e))\ge\frac12$,
\begin{equation}\label{eq:thick}
h(e^*)+h(e)\cos\vartheta\le(1-\xi)|\sfl-\sfl^*|+\xi|\sfr-\sfr^*|\le(1-\sigma)a+\sigma b .
\end{equation}
Now consider a strip with $H<H_2$ at which the chain does not stop by (S) or (M). Part 4, which is proved below, applies to it. The right-hand side of~\eqref{eq:thick} is increasing in $\sigma$. So as long as we know that $h(e)\le h$ and $H\le H'$, this side is at most
\[
J=\max\bigl(b_3,\ g_1+\sigma(h)(b_1-g_1),\ g_2+\sigma(h)(Y_0-g_2)\bigr)
\]
(if $b<b_3$, both gaps are smaller than $b_3$), and $\cos\vartheta\ge k'$ with $s'=H'/d(H')$ and $k'=\sqrt{1-s'^2}$. Since $h(e)\le h(e^*)$, we get $h(e)(1+k')\le J$ and $H\le J+h(e)(1-\cos\vartheta)\le J+h(1-k')$. We start with $h=H_2/2$ and $H'=H_2$ and apply this twelve times. This gives $h(e)\le\bar h$, $H\le\bar H$, $|\sin\vartheta|\le\bar s$ and $\cos\vartheta\ge\bar k$. Then \eqref{eq:thick} and $a\le b$ imply $(1+\bar k)h(e)\le b$.

\emph{One step.} Consider a strip at which the chain does not stop. The triangle $T=(\sfl,\sfr,v)$ is thin, and $|e|\ge2\bar d>1.97>c$ by (Z3), so $e$ is not the shortest side of $T$. With the names chosen above, $|v-\sfr|<c$, and the smallest angle of $T$ is at $\sfl$ and is less than $C$. Let $e'=[\sfl,v]$. If $\sfl+\xi(\sfr-\sfl)$ is the foot on $e$, the point $\sfl+\xi(v-\sfl)$ of $e'$ has the distance $\xi|\sfr-v|<\sigma(\bar h)c=\Delta_c$ from it, so $h(e')<h(e)+\Delta_c$. Therefore the thickness of the new pair is less than $\bar H+\Delta_c<H_2$ by (Z2). The new pair is again a strip. Seen from $\sfl$, the direction to the origin is obtained from the direction of $e$ by turning by an angle $\phi\le\tan\phi\le\bar\phi$ to one side, and the direction to $v$ by turning by less than $C$ to the other side. The sum of these angles is acute by (Z4), so the foot on the line through $e'$ is on the correct side of $\sfl$. The angle between the directions $\sfr\to0$ and $v\to\sfl$ is less than $\bar\phi+C$, so
\[
(0-v)\cdot\frac{\sfl-v}{|\sfl-v|}\ge|\sfr|\cos(\bar\phi+C)-|\sfr-v|>\cos(\bar\phi+C)-c>0
\]
by (Z4), and the foot is also on the correct side of $v$. The angle $\vartheta$ changes by less than $C$ in one step. Before the step $|\vartheta|\le\arcsin\bar s<\bar s/\bar k$, so after the step $|\vartheta|<\bar s/\bar k+C<1$ by (Z6). Finally $e'\ne e^*$: the origin lies strictly on the left of $\sfl\to v$, so $e'$ cannot coincide with $e^*$ with the same direction, and the opposite direction would contradict $|\vartheta|<1$. Every pair of sides in the chain is the first strip or arises in this way, so the first statements of part 1 follow by induction. The numbers $h(e)$ and $h(e^*)$ are at most $H_0\le h_e$ for the first strip, at most $\bar h+\Delta_c\le h_e$ for a side that has just been replaced, and at most $\bar H\le h_e$ for a side that has not been replaced in the last step.

\emph{Part 2.} The angle at $\sfl$ between the direction to the origin and the replaced side increases, so $h(e')>h(e)$. Hence, on each of the two sides of the origin, no side of $\Tr$ is used twice. All attached triangles meet the closed disc with centre $0$ and radius $\bar h$, and there are only finitely many triangles with this property.

\emph{Part 3, turning.} In one step we use coordinates such that the foot on $e$ is the origin of the coordinates, $e$ lies on the horizontal axis, the point $0$ is $(0,h)$ with $h=h(e)$, and $\sfr=(p,0)$. Then $v=(p-s\cos A,-s\sin A)$, where $s=|\sfr-v|$ and $A$ is the angle of $T$ at $\sfr$. We have
\[
|0\sfr|\,|0v|\,\sin\angle(\sfr0v)=s\,(p\sin A+h\cos A),
\]
and from $\sfr$ to $v$ one turns away from $e^*$ if $p\sin A+h\cos A>0$. Here $\bar d\le p\le2R-d(h)$. The angle $B$ of $T$ at $v$ satisfies $\sin B=|e|/(2R_T)\ge\nu$, where $R_T$ is the radius of the circumscribed circle, so $B\in[\arcsin\nu,\pi-\arcsin\nu]$. The angle at $\sfl$ lies in $(0,C)$. So $A\in(\arcsin\nu-C,\pi-\arcsin\nu)$. If $A\le\frac\pi2$, then $p\sin A+h\cos A\ge\bar d\sin(\arcsin\nu-C)$. If $A>\frac\pi2$, then $\sin A\ge\nu$ and $|\cos A|\le\sqrt{1-\nu^2}$ give $p\sin A+h\cos A\ge\bar d\nu-\bar h\sqrt{1-\nu^2}$. The smaller one of these two bounds is the number $\bar q$ in (Z7). Moreover $|\sfr|^2=p^2+h^2\le F(\bar h)$, and since the foot on $[\sfl,v]$ lies in this side and $h([\sfl,v])\le\bar h+\Delta_c$, we have $|v|^2\le F(\bar h+\Delta_c)$. So (Z7) gives $\sin\angle(\sfr0v)\ge s/2$.

For the short side $[\mathsf b_1,\mathsf b_2]$ of $T_0$ we have $|\mathsf b_1||\mathsf b_2|\sin\angle(\mathsf b_10\mathsf b_2)=|\mathsf b_1-\mathsf b_2|\,t_0$, where $t_0$ is the distance from the origin to the line $\mathsf b_1\mathsf b_2$, that is, $|z|$ times the sine of the angle between the lines $\mathsf az$ and $\mathsf b_1\mathsf b_2$. This angle lies between the angle of $T_0$ at $\mathsf b_1$ and $\pi$ minus the angle at $\mathsf b_2$. The two long sides have length at least $2d(H_0)$, so the sines of these two angles are at least $d(H_0)/R=\nu_0$. Therefore $t_0\ge z_0\nu_0$. Since $|\mathsf b_1|^2,|\mathsf b_2|^2\le F(H_0)$, (Z8) gives $\sin\angle(\mathsf b_10\mathsf b_2)\ge|\mathsf b_1-\mathsf b_2|/2$. Since $0\in T_0$, this segment turns in the same direction as the segments that are attached later.

If $|p|,|p'|\ge1$ and the angle between $p$ and $p'$ seen from the origin is $\omega$, then $|p-p'|^2\ge2(1-\cos\omega)$, that is, $\omega\le2\arcsin(|p-p'|/2)$. So a single segment turns by at most $2\arcsin(c_0/2)<0.6$. On the other hand, in every strip the feet lie in the sides, so the angle between the two right ends, seen from the origin, is at most $|\vartheta|+2\arctan(h_e/d(h_e))<2$. If the segments of a path are attached one after the other, the sum of the angles by which they turn cannot jump from a number below $2$ to a number above $2\pi-2$. So this sum is indeed the angle between the two ends of the path. Let $\omega$ be this angle, and let $\omega_i$ and $s_i$ be the angles and the lengths of the segments. Then $\omega=\sum\omega_i\ge\sum\sin\omega_i\ge\sum s_i/2$. So if the two ends have the distance $a\le g_2$, the length of the path is
\[
\sum s_i\le2\omega\le4\arcsin\frac a2\le\frac{2a}{\sqrt{1-a^2/4}}\le2.01a
\]
by (Z9).

\emph{Part 3, distance of the lines.} Let $\delta=0.8$. The line through a single segment of a path has distance at least $\delta$ from the origin. For an attached segment $[\sfr,v]$ this distance is $p\sin A+h\cos A\ge\bar q$, see (Z7), and for the short side of $T_0$ it is $t_0\ge z_0\nu_0$, see (Z8). Now let $p,p'$ be two vertices of one path, let $\omega'$ be the angle between them seen from the origin, let $\ell$ be the line through them, and let $t$ be the distance from the origin to $\ell$. The angle $\omega'$ is at most the angle between the two ends of the path, so $\omega'\le2\arcsin((Y_0+c)/2)$; the inequality $b<Y_0+c$ for all strips follows from parts 4 and 5.

If the foot on $\ell$ lies in $[p,p']$, its direction divides $\omega'$ into two parts, one of which is at most $\omega'/2$. So $t\ge\cos(\omega'/2)\ge\sqrt{1-(Y_0+c)^2/4}\ge0.8$ by (Z10).

If the foot does not lie in $[p,p']$, we may assume, after exchanging the names and a reflection, that the distance from the origin increases from $p$ to $p'$. Suppose that $t<\delta$. Since $|p|\ge1>\delta$, there are two lines through $p$ with distance $\delta$ from the origin. Let $\hat\ell$ be the one that moves away from the origin in the direction in which the path turns. At $p$ the angle between $\ell$ and the radial direction is smaller than the angle between $\hat\ell$ and the radial direction, since the sines of these angles are $t/|p|$ and $\delta/|p|$. So $p'$ lies on the outer side of $\hat\ell$, that is, the side that does not contain the origin. Let $y$ be the last point of the path from $p$ to $p'$ that lies on $\hat\ell$; possibly $y=p$. Since the path turns in one direction, $y$ is $p$ or a point of $\hat\ell$ that is farther away from the foot on $\hat\ell$ than $p$. The path leaves $y$ strictly to the outer side. So at $y$ the angle between the next segment and the radial direction is smaller than the angle between $\hat\ell$ and the radial direction. The distance from the origin to the line through this segment is $|y|$ times the sine of the former angle, so it is smaller than $\delta$. This is a contradiction.

\emph{Part 4.} Since (S) does not apply, $b\ge b_3$ implies $a<g_1$, and $b\ge b_1$ implies $a<g_2$. In the latter case $b<Y_0$, because (M) does not apply either.

\emph{Part 5.} The chain does not stop by (S) or (M) at the first strip, because $a=0$ and $b<c_0<Y_0$. The strip at which the chain stops arises in one step from a strip as in part 4. Let $a'\le b'$ be the gaps of that strip. The attached triangle is thin, so one of the two gaps has changed by less than $c$. If $b'<b_3$, the gaps are now smaller than $b_3$ and $b_3+c$, and $b_3<b_1<g_2+c$ and $b_3+c<Y_0$ by (Z1). Let $a'<g_1$ and $b'<b_1$. If the gap $a'$ has changed, the gaps are smaller than $b_1$ and $g_1+c$, and $b_1<g_2+c$ and $g_1+c<Y_0$ by (Z1). If $b'$ has changed, they are smaller than $g_1$ and $b_1+c$. Let finally $a'<g_2$ and $b'<Y_0$. If $a'$ has changed, the gaps are smaller than $g_2+c$ and $Y_0$. If $b'$ has changed, one gap is still smaller than $g_2$, so the chain does not stop by (S), and $b<Y_0+c$. In all cases $b<Y_0+c$.

If the chain stops by (M), then $b\ge Y_0=c_0+2g'$, so $(b-c_0)/2\ge g'$. Follow the path on the side of the larger gap, starting at $\sfV$, and let $\sfM$ be the first vertex whose distance from $\sfV$ is at least $(b-c_0)/2$. It exists because $\sfZ$ has this property. The preceding vertex is closer to $\sfV$ than $(b-c_0)/2$, so $|\sfM-\sfV|<(b-c_0)/2+c_0=(b+c_0)/2$, and $|\sfM-\sfZ|>b-(b+c_0)/2=(b-c_0)/2$.
\end{proof}

\begin{lemma}\label{lem:move}
Let $[P,Q]$ be a side of a strip in the chain and let $h=h([P,Q])$. Let $P'$ be a point with $|P'|\ge1$, $|P-P'|=\delta\le b_3$ and $|P'-Q|\le2R+b_3$. Give the distance from the origin to the line $PQ$ the positive sign on the inner side of the strip, that is, on the side of the origin, and determine the sign for the other lines by continuity while the end moves from $P$ to $P'$ along the segment. Then the signed distance from the origin to the line $P'Q$ lies in $[h-0.62\delta,\ h+0.62\delta]$.
\end{lemma}

\begin{proof}
Let $P_s=P+s(P'-P)$ for $0\le s\le1$. Since $|P-Q|\ge2d(h_e)>b_3\ge\delta$, we have $P_s\ne Q$. Choose a unit normal vector $n_s$ of the line $P_sQ$ that depends continuously on $s$, let $f_s=Q+t_s(P_s-Q)$ be the foot of the perpendicular from the origin, and let $h_s$ be the signed distance: $0=f_s+h_sn_s$, $h_0=h\ge0$, $0<t_0<1$. The point $Q+t_s(P_{s'}-Q)=f_s+t_s(s'-s)(P'-P)$ lies on the line $P_{s'}Q$. So for all $s,s'\in[0,1]$
\begin{equation}\label{eq:move}
h_{s'}=h_s\,(n_s\cdot n_{s'})-t_s\,(s'-s)\,(P'-P)\cdot n_{s'} .
\end{equation}
With $s=0$ this gives $|h_{s'}|\le h+\delta\le h_e+b_3<0.6$ for all $s'$. On the other hand $|Q|\ge1$ and $|P_{s'}|\ge\sqrt{1-\delta^2/4}>0.9$, so the foot is never an end point, and by continuity $0<t_s<1$ for all $s$. We have $(1-t_s)|P_s-Q|=\sqrt{|P_s|^2-h_s^2}$ and $|P_s-Q|\le2R+b_3$. For $s=0$ and $s=1$ we have $|P_s|\ge1$ and $|h_s|\le h_e+b_3$. If $h_s=0$, then $\sqrt{|P_s|^2-h_s^2}=|P_s|\ge\sqrt{1-b_3^2/4}>d(h_e+b_3)$. So for all these $s$ we have $(1-t_s)(2R+b_3)\ge d(h_e+b_3)$, that is, $t_s\le0.62$ by (Z11).

With $s=0$ and $s'=1$, \eqref{eq:move} gives $h_1\le h+0.62\delta$. If $h_1\ge0$, then $s=1$ and $s'=0$ give $h\le h_1+0.62\delta$. If $h_1<0$, there is $s$ with $h_s=0$. For this $s$ we use $s'=0$ and $s'=1$ and obtain $h\le t_ss\delta$ and $h_1\ge-t_s(1-s)\delta$, so $h_1\ge h-t_s\delta\ge h-0.62\delta$.
\end{proof}

\section{Transfer to the cells}\label{sec:transfer}

If $T_0$ is fat, we speak of the case (T). Otherwise the chain stops by one of the rules (S), (M) and (F). In each of these four cases we choose a similarity $\Sm$ with scale $\lambda\ge1$ from the original plane to the frame of one of the families, and we show that $x=\Sm(0)$ is a required position. We write $m=m(x)$. All holes are images of points of $E'$, so $|x-p_k|\ge\lambda$ and therefore $\lambda\le m$. A length $\ell$ in the original plane becomes $\lambda\ell\le m\ell$.

\paragraph{Case (T).} Let $\alpha_T\ge\beta_T\ge\gamma_T$ be the angles of $T_0$ and let $R_T<R$ be the radius of its circumscribed circle. We map this circle to the circle with centre $0$ and radius $R$ such that the vertices with the angles $\alpha_T,\beta_T,\gamma_T$ go to $p_0,p_1,p_2$. So $\lambda=R/R_T>1$, $\beta=2\beta_T$, $\gamma=2\gamma_T$. Since $\alpha_T$ is the largest angle, $\beta+\gamma=2(\pi-\alpha_T)\le\frac{4\pi}3$ and $2\beta+\gamma\le2\pi$. Moreover $x\in\Sm(T_0)$. So (A1)--(A3) hold for every width $\wid$.

\paragraph{Case (F).} Now $T$ is not thin. We map $T$ to $p_0,p_1,p_2$ with $\lambda=R/R_T>1$, where $p_0$ is the image of the vertex that does not lie on $e$. Let $\beta_1,\beta_2$ be the angles at $p_1,p_2$, and $\beta=2\beta_1$, $\gamma=2\beta_2$. We have $|e|\ge2\bar d>1.97$, so the angle at $p_0$ has a sine of at least $\nu>\frac{\sqrt3}2$ and is therefore greater than $\frac\pi3$. The point $x$ lies beyond $e$ at the distance $\hat h=\lambda h(e)$, and its foot lies in $e$. It is not outside the other two sides, because at the ends of $e$ the angle between $e$ and the direction to $x$ is less than $\bar\phi$ and the angle of $T$ is at most $\pi-2C$, so that their sum is less than $\pi$ by (Z5). Since $T$ is not thin, $\beta,\gamma\ge2C$.

Choose $p_1,p_2$ such that $\beta_1\ge\beta_2$, choose a leaf of family~A whose box contains $(\beta,\gamma)$, and let $\wid_A$ be its width. If $\hat h\le\wid_Am$, then $x$ is a required position for this leaf by (A3).

Now let $\hat h>\wid_Am$. This time we choose the names such that $p_2$ is the image of the end of $e$ on the side of the larger gap (either end if the gaps are equal), and we let $q$ be the image of the end of $e^*$ on this side. By part 1 of Lemma~\ref{lem:chain} $|q-p_2|=\lambda b\ge(1+\bar k)\hat h>(1+\bar k)\wid_A$, by part 4 $|q-p_2|<Y_0\lambda\le Y_0m$, and $|q-p_1|<\lambda(2R+a)$. For the number $\gst$ in (Q2) and (Q4) we have $a<\gst$ by part 4: if $|q-p_2|\ge b_1m$, then $b\ge b_1$ and $a<g_2$; if $|q-p_2|\ge b_3m$, then $b\ge b_3$ and $a<g_1$; and in all cases $a<b_3$. So $|q-p_1|\le(2R+\gst)m$. Since $T$ is a triangle of a Delaunay triangulation, $q$ is not inside its circumscribed circle, that is, $|q|\ge R$. This is (Q2).

By part 3 of Lemma~\ref{lem:chain}, the line through the two end points on the side of the larger gap has distance at least $0.8$ from the origin. So the distance from $x$ to the line $p_2q$ is at least $0.8\lambda\ge0.8$, and the modulus of the cross product in (Q3) is $|q-p_2|$ times this distance. The sign is as in (Q3), because, seen from $x$, one turns from $p_2$ to $q$ in the same direction as from $p_1$ to $p_2$.

(Q4) follows from Lemma~\ref{lem:move}. If the end of $e^*$ on the side of the smaller gap is moved to the corresponding end of $e$, whose image is $p_1$, then the distance decreases by at most $0.62a$. Moreover $h(e^*)\ge h(e)$, $\lambda a\le\lambda b=|q-p_2|$ and $\lambda a\le\gst m$. We have to show that the sign in Lemma~\ref{lem:move} agrees with the sign in (Q4). We may assume that the larger gap is on the right, that $e$ is horizontal and that the origin is above $e$. Let $\psi$ be the angle from the direction $\sfl\to\sfr$ to the direction $\sfl\to\sfr^*$, measured counterclockwise, and let $\alpha$ be the angle of $T$ at $\sfl$. Then $C\le\alpha\le\pi-\arcsin\nu-C$. Let $H=h(e)+h(e^*)\le\bar H$, let the foot on $e$ be the origin of the coordinates, and let $y$ be the distance from the foot on $e^*$ to $\sfr^*$. Then the vertical coordinate of $\sfr^*$ is $h(e)+h(e^*)\cos\vartheta+y\sin\vartheta$. We have $d(H)\le y\le2R-d(H)$, because both end points of $e^*$ have at least the distance $d(H)$ from the foot, and $|\sin\vartheta|\le H/d(H)$ (see the paragraph on the angle of a strip in the proof of Lemma~\ref{lem:chain}). So the vertical coordinate is at most $H+(2R-d(H))\frac H{d(H)}$ and at least $H\cos\vartheta-(2R-d(H))\frac H{d(H)}$. Both bounds are extreme for $H=\bar H$, so it lies in $[-0.117,0.758]$. The horizontal distance of $\sfr^*$ from $\sfl$ is at least $d(\bar H)\bar k-\bar H\bar s+d(\bar h)>1.75$. So $-0.067\le\psi\le0.41$ and $0.10<\alpha+\psi<2.23<\pi$. Therefore the vertex of $T$ that corresponds to $p_0$ lies on the inner side of the line $\sfl\sfr^*$, as required.

Finally $\hat h=\lambda h(e)\le\bar hm\le0.1665m$ by (Z3). So if a leaf of family~Q contains $(\beta,\gamma,a',\theta)$ with $a'=\log|q-p_2|$, and if its width is at most $\wid_A$, then $x$ is a required position for this leaf. Note that $q$ lies on the same side of the line through $e$ as $x$. Indeed, if $e$ is horizontal, $x$ is above $e$ and $t$ is the angle of the direction of $q-p_2$, then the distance from the origin to the line through the images of these points under $\Sm^{-1}$ is $p\sin t+h(e)\cos t\ge0.8>\bar h$ with some $p>0$, so $\sin t>0$. Hence $|\theta|<\frac\pi2$.

\paragraph{Case (S).} After reflections we may assume that the smaller gap is on the left and that the longer one of the two sides is the lower side. We map the longer side to $[-R,R]$, so $\lambda$ is $2R$ divided by its length, and $\lambda>1$. The points $p_0,p_1$ are the left and the right end of the longer side, and $p_2,p_3$ are the left and the right end of the other side. (S1) follows from the definition of a strip and from $H<H_2$, (S2) follows from the rule (S) and $\lambda\ge1$, (S3) from part 5 of Lemma~\ref{lem:chain}, and (S4) from part 3 in the same way as (Q3).

\paragraph{Case (M).} We assume that the larger gap is on the right. After a reflection the longer one of the two sides is the lower side, and we call it $e$. Let $\sfV,\sfZ$ be the right ends of $e,e^*$ and let $\sfl,\sfl^*$ be their left ends. Let $\sfM$ be the vertex from part 5 of Lemma~\ref{lem:chain} for this choice of $\sfV$, and let $[\sfL,\sfM]$ be a side of a strip of the chain that had $\sfM$ as its right end. The point $\sfL$ lies on the left path, whose length is at most $2.01a<2.01g_2$ by part 3.

If $|e|\ge|[\sfL,\sfM]|$, we map $e=[\sfl,\sfV]$ to $[-R,R]$ and use family~M with $\sfU=\sfl$. (We use the same names for the points and their images.) From $2|\sfM-\sfV|<b+c_0$ we get $2\ell_a\le|\sfZ-\sfV|+c_0m$. The images of the other two sides have length at most $2R$, so $|\sfZ-\sfU|\le|\sfZ-\sfl^*|+|\sfl^*-\sfl|\le2R+g_2m$ and $|\sfM-\sfU|\le|\sfM-\sfL|+|\sfL-\sfl|\le2R+2.01g_2m$. The point $x$ is above $e$, and Lemma~\ref{lem:move}, where the end $\sfl^*$ of $e^*$ is moved to $\sfl$ and $\delta=a<g_2<b_3$, gives $h_t\ge-0.62g_2m$ and $h_b+h_t\le(H_2+0.62g_2)m$.

If $[\sfL,\sfM]$ is longer than $e$, we may assume that $|\sfM-\sfV|\le|\sfZ-\sfM|$; if necessary, we apply another reflection and exchange the names $\sfV$ and $\sfZ$, $\sfl$ and $\sfl^*$, and $e$ and $e^*$. We map $[\sfL,\sfM]$ to $[-R,R]$ and use family~N with $\sfU=\sfL$. We have $|\sfV-\sfU|\le|\sfV-\sfl|+|\sfl-\sfL|\le2R+2.01g_2m$, and the same bound holds for $|\sfZ-\sfU|$. Lemma~\ref{lem:move} is applied to $e$ and to $e^*$, with $\delta=|\sfl-\sfL|$ and $\delta=|\sfl^*-\sfL|$. The sum of these numbers is at most $2.01g_2<b_3$. So $h_b,h_t\ge-1.25g_2m$ and $h_b+h_t\le(H_2+1.25g_2)m$. Since $[\sfL,\sfM]$ was a side of a strip, the foot of $x$ lies in it, that is, $|\Real x|\le R$, and $|\Imag x|\le h_em\le H_2m$.

In both cases the remaining conditions of (M1) follow from part 5 of Lemma~\ref{lem:chain} and from $b\ge Y_0\ge b_2$, and (M3) follows from part 3 in the same way as (Q3).

\paragraph{The ranges of the coordinates.} In the families S, M and N the foot of $x$ on the side $[-R,R]$ lies in this side, and the height of $x$ is at most $H_2m$. So $m^2\le R^2+H_2^2m^2$, that is, $m\le\bar m<1.3$. In the families A and Q the point $x$ lies in the triangle or beyond $e$ at a distance of at most $\bar hm$, and the radius of the circumscribed circle is $R$, so again the distance to the nearest vertex is at most $\bar m$. Therefore $x$ lies in the window $[-1.44,1.44]^2$, and the coordinates lie in the following \emph{root boxes}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
family & root boxes \\ \midrule
A & $\beta,\gamma\in[0,4]$ \\
Q & $\beta,\gamma\in[0,4]$, $a\in[-4.8,0]$, $\theta\in[-2.4,2.4]$ \\
S & $a\in[-4,0.8]$, $\theta\in[-2.4,2.4]$, $b\in[-3,0]$, $\varphi\in[-2.4,2.4]$ \\
M & $a,b\in[-6.5,1.5]$, $\theta\in[-2.4,2.4]$, and $\varphi\in[-2.4,2.4]$ or $\varphi\in[2.4,2.7]$ \\
N & $a,b\in[-6.5,1.5]$, $\theta,\varphi\in[-2.4,2.4]$ \\ \bottomrule
\end{tabular}
\end{center}
We use (Z12). For family~S we have $\ell_a\ge g_2>\ee^{-4}$, $\ell_a\le(g_2+c)\bar m<\ee^{0.8}$, $\ell_b\ge g_1>\ee^{-3}$ and $\ell_b\le\max(Y_0,b_1+c)\,\bar m<1$. For the families M and N we have $g'>\ee^{-4}$. The lengths $|\sfM-\sfV|$ and $|\sfZ-\sfM|$ are at most the length of the path on the side of the larger gap, which is at most $4\arcsin(b/2)\le2b/\sqrt{1-b^2/4}$ with $b<Y_0+c<1$. So they are less than $2.5(Y_0+c)\bar m<\ee^{3/2}$. For family~Q we have $|q-p_2|\ge(1+\bar k)\wid_A>\ee^{-24/5}$ and $|q-p_2|\le Y_0\bar m<1$. In the families A and Q $\beta+\gamma\le\frac{4\pi}3$ and $\beta,\gamma\ge2C$, so both numbers are less than $4$.

It remains to consider the directions. In the families S, M and N the direction from $x$ to the right end of $[-R,R]$ has an angle $\delta_x$ with $|\delta_x|\le\arcsin H_2<0.571$. The next vertex is reached by turning counterclockwise by less than $\pi$, so the direction of the vector to this vertex lies in $(\delta_x,\delta_x+\pi)$. Hence $\theta$ or $\varphi$ lies in $(\delta_x-\frac\pi2,\delta_x+\frac\pi2)\subset(-2.15,2.15)$. The same holds on the left side, and for $\sfV$ in family~N, which is reached by turning clockwise. For the coordinate $\varphi$ of family~M the direction from $x$ to $\sfM$ takes the place of $\delta_x$. Since $x$ is above $e$, the direction to $\sfV$ lies in $[-0.571,0]$, and the angle from $\sfV$ to $\sfZ$ is at most $2\arcsin((Y_0+c)/2)<1$ by (Z10). So the direction to $\sfM$ lies in $[-0.571,1)$ and $\varphi\in(-2.15,2.571)$. For family~Q we have shown that $|\theta|<\frac\pi2$.

\section{The cover and the proof of Theorem~\ref{thm:main}}\label{sec:proof}

The following statement about the certificate \texttt{cert\_L05395.txt} is verified by computer.
\begin{itemize}[leftmargin=3em]
\item[(K)] For each family, the boxes of the leaves fill the root boxes. All cells satisfy (C1)--(C5), and the empty cells contain no required position. For every leaf of family~Q, all leaves of family~A whose closed boxes meet its closed $(\beta,\gamma)$-box or this box with $\beta$ and $\gamma$ exchanged have at least the width of the leaf of family~Q.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that $L<R/2$. In each of the four cases of Section~\ref{sec:transfer} the coordinates of the holes lie in a root box, so by (K) they lie in the box of a leaf. (In the families A and Q the frame is turned by the angle $\chi$, which depends on the leaf, whereas the coordinates do not depend on it. So we first choose the leaf and then turn $\Sm$ accordingly. The conditions (A1)--(A3) and (Q1)--(Q4) are not affected by this, and $x$ stays in the window, because $|x|<1.44$. The same applies to the proof of Theorem~\ref{thm:obt}.) The similarity $\Sm$ and the point $x=\Sm(0)$ satisfy the assumptions of Proposition~\ref{prop:cell}, and we get a contradiction. For the families A and Q we also have to consider the widths. In the case (T) the width is irrelevant. In the case (F) with $\hat h\le\wid_Am$ the chosen leaf of family~A gives the contradiction. If $\hat h>\wid_Am$, consider a leaf of family~Q whose box contains the coordinates. Its $(\beta,\gamma)$-box, or this box with $\beta$ and $\gamma$ exchanged, meets the box of the chosen leaf of family~A. So by (K) its width $\wid$ is at most $\wid_A$, and $x$ is beyond $e$ at a distance greater than $\wid m$. Hence $x$ is a required position for this leaf, and we get a contradiction again. Therefore $L\ge R/2=0.5395$.
\end{proof}

\section{Central triangles that are not acute}\label{sec:obt}

Let $f$ be as in Theorem~\ref{thm:obt}, let $\rho$ be the hyperbolic density of $f(\Dd)$, $E_0=\C\setminus f(\Dd)$, and let $w_0$ be a point of minimal density.

\paragraph{Central triangles.} For $a\in\C$ let $\Phi(a)=\dist(a,E_0)^2-|a-w_0|^2$. Since $f(\Dd)$ is bounded, $\dist(\cdot,E_0)$ is bounded, and $\Phi$ attains its maximum at some point $a^*$. This maximum is positive, because $\Phi(w_0)>0$. Let $r=\dist(a^*,E_0)>0$ and $\mathcal K=E_0\cap\partial D(a^*,r)$. Then $D(a^*,r)\subset f(\Dd)$.

We claim that $w_0$ lies in the convex hull of $\mathcal K$. Otherwise there are a unit vector $\mathbf v$ and $\eta>0$ such that $(w_0-p)\cdot\mathbf v\ge2\eta$ for all $p\in\mathcal K$. For $t>0$ let $p_t\in E_0$ be a point nearest to $a^*+t\mathbf v$. For $t\to0$ the limit points of $p_t$ belong to $\mathcal K$, so $(w_0-p_t)\cdot\mathbf v\ge\eta$ if $t$ is sufficiently small, and
\begin{align*}
\Phi(a^*+t\mathbf v)&=|a^*+t\mathbf v-p_t|^2-|a^*+t\mathbf v-w_0|^2\\
&=|a^*-p_t|^2-|a^*-w_0|^2+2t\,(w_0-p_t)\cdot\mathbf v\ \ge\ \Phi(a^*)+2t\eta ,
\end{align*}
a contradiction. By Carath\'eodory's theorem $w_0$ lies in a triangle with vertices in $\mathcal K$, or in a segment between two points of $\mathcal K$. Such a triangle is called a \emph{central triangle} of $f$; there may be several. Its circumscribed circle is $\partial D(a^*,r)$, and $D(a^*,r)\subset f(\Dd)$, so $L_f\ge r$. Therefore Corollary~\ref{cor:obt} follows from Theorem~\ref{thm:obt}.

\begin{proof}[Proof of Theorem~\ref{thm:obt}]
Let $R_2=\frac{10866}{10000}$. Suppose that the circumscribed circle of $T$ has a radius $r\le R_2/2$. Let $\tau=\rho(w_0)$. This is the minimum of $\rho$, and by the Schwarz--Pick inequality $\tau\le\rho(f(0))|f'(0)|\le2$. Let $\Omega=\tau(f(\Dd)-w_0)$. This domain is bounded, $u=\log\rho_\Omega\ge0=u(0)$, and the statements (1), (3) and (4) of Lemma~\ref{lem:norm} hold for all points of $E=\C\setminus\Omega$, because the assumption $L<R/2$ was used only for (2). So Lemma~\ref{lem:pieces}, Lemma~\ref{lem:grad} and Proposition~\ref{prop:cell} hold with points of $E$ instead of $E'$.

The triangle $\tau(T-w_0)$ has its vertices in $E$, it contains $0$, and its circumscribed circle has the radius $\tau r\le R_2$. Let $\alpha_T\ge\beta_T\ge\gamma_T$ be its angles. We map it by a similarity $\Sm$ with scale $\lambda=R_2/(\tau r)\ge1$ to the frame of family~A, where now the circle has the radius $R_2$, such that the vertices with these angles go to $p_0,p_1,p_2$. Let $\beta=2\beta_T$ and $\gamma=2\gamma_T$. Then $\beta\ge\gamma\ge2C_0$, and since $T$ is not acute, $\alpha_T\ge\frac\pi2$, that is, $\beta+\gamma\le\pi$. The point $x=\Sm(0)$ lies in the closed triangle.

The following statement about the certificate \texttt{cert\_obtuse.txt} is verified by computer.
\begin{itemize}[leftmargin=3em]
\item[(K$_2$)] The boxes of the leaves (family A, $R=R_2$) fill $[0,4]^2$. All cells satisfy (C1)--(C5), where the required positions are now the points $x$ of the closed triangle with $|x-p_k|\ge1$ for all $k$, for those $(\beta,\gamma)$ with $\beta\ge\gamma\ge2C_0$ and $\beta+\gamma\le\pi$. The empty cells contain no required position.
\end{itemize}
Proposition~\ref{prop:cell}, applied to a leaf whose box contains $(\beta,\gamma)$, gives a contradiction. Hence $r>R_2/2=0.5433$.
\end{proof}

\section{The certificate files}\label{sec:format}

A certificate is a text file with a sequence of decimal integers that are separated by blanks or line breaks. The positions of the line breaks have no meaning. The certificate for Theorem~\ref{thm:main} is \texttt{cert\_L05395.txt} ($43\,725\,486$ bytes), the one for Theorem~\ref{thm:obt} is \texttt{cert\_obtuse.txt} ($152\,665$ bytes). Their SHA-256 values are
\begin{center}\footnotesize
\texttt{e511af4b04634705ab1f08f51858006aae851df7aae52f6563bb290ecc399ff1}\\
\texttt{1daa56104870ba32d80f57fb7d2c8b3be0b528e2aa5af280b6f818a21cb37a4c}
\end{center}

\paragraph{Header.} The header consists of the following integers, in this order.
\begin{itemize}
\item $\mathtt{GB}$ and $\mathtt{CB}$. Vertices, poles and centres are integer multiples of $2^{-\mathtt{GB}}$, and coefficients are integer multiples of $2^{-\mathtt{CB}}$. In both files $\mathtt{GB}=16$ and $\mathtt{CB}=26$.
\item Numerator and denominator of $R$, $C$, $C_0$, $g_1$, $g_2$, $b_1$, $b_2$, $g'$, $H_2$.
\item The denominator $\mathtt{wd}$ of the widths, the denominator $\mathtt{ud}$ of the coordinates of the boxes, and the number of leaves. In both files $\mathtt{wd}=1000$ and $\mathtt{ud}=1280$.
\end{itemize}
In the certificate for Theorem~\ref{thm:obt} we have $R=\frac{10866}{10000}$ and $C=C_0=\frac14$, the other constants have the values of Section~\ref{sec:const}, and the widths are $0$ and are not used.

\paragraph{Leaves.} For every leaf there follow, in this order:
\begin{itemize}
\item the family ($1$: A, $2$: S, $3$: M, $4$: N, $5$: Q) and the integer $\wid\cdot\mathtt{wd}$, which is not used for the families S, M and N;
\item $d$ pairs $\mathtt{lo}_\mu,\mathtt{hi}_\mu$. The $\mu$-th coordinate of the configuration, in the order of Section~\ref{sec:cells}, is $\frac{\mathtt{lo}_\mu+\mathtt{hi}_\mu}{2\,\mathtt{ud}}+\eta_\mu\frac{\mathtt{hi}_\mu-\mathtt{lo}_\mu}{2\,\mathtt{ud}}$;
\item the number of pieces, which is $0$ for an empty cell.
\end{itemize}

\paragraph{Pieces.} The first piece of a cell is the central piece, and the others are hole pieces. Each piece consists of:
\begin{itemize}
\item five integers: $k$ (the number of the hole, or $-1$ for the central piece), the degree $N$ of the polynomial, the number of poles, the number of vertices, and $8\varsigma$;
\item for the central piece the real and the imaginary part of the centre $\cc$;
\item for each pole the real and the imaginary part of $b_j$ (for $\eta=0$) and the number $o(j)$ of the hole that owns it;
\item the coefficients: first $c_n$ ($n=1,\dots,N$ for the central piece and $n=0,\dots,N$ for a hole piece), then $a_j$. Every coefficient consists of $1+d+\frac{d(d+1)}2$ complex numbers (real part, imaginary part): the constant term, the coefficients of $\eta_1,\dots,\eta_d$, and those of $\eta_\mu\eta_{\mu'}$ with $\mu\le\mu'$ in lexicographic order;
\item the vertices in counterclockwise order: for each vertex the position for $\eta=0$ and the $d$ coefficients of $\eta_1,\dots,\eta_d$, all of them complex numbers.
\end{itemize}

The certificate for Theorem~\ref{thm:main} has the following leaves. The last column is the computing time of the program \texttt{landau\_tm}.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
family & leaves & cells & empty cells & CPU time \\ \midrule
A & $374$ & $294$ & $80$ & $20$ s \\
S & $866$ & $269$ & $597$ & $0.5$ h \\
M & $1529$ & $420$ & $1109$ & $5.4$ h \\
N & $1002$ & $269$ & $733$ & $2.9$ h \\
Q & $2321$ & $697$ & $1624$ & $0.8$ h \\ \midrule
total & $6092$ & $1949$ & $4143$ & $9.6$ h \\ \bottomrule
\end{tabular}
\end{center}
The certificate for Theorem~\ref{thm:obt} has $44$ leaves, $18$ cells and $26$ empty cells.

\section{The programs}\label{sec:prog}

The archive~\cite{Art} contains two programs that verify the conditions for the cells. Both read the certificates and nothing else.

\subsection{\texttt{landau\_int}}

This program verifies all parts of (K) and (K$_2$) and the inequalities (Z1)--(Z12). It uses no floating-point arithmetic. All numbers are integer multiples of $2^{-48}$ that are stored in $64$ bits, and products are formed in $128$ bits. Divisions and shifts round down, so every component has an error of less than one unit $2^{-48}$. If a stored value exceeds $2^{61}$, the test counts as undecided.

A function on a box is represented by a Taylor model, that is, a polynomial $\sum_ac_at^a$ in variables $t\in[-1,1]^V$ and a bound for the absolute value of the remainder. The variables are the coordinates of $\eta$ on the box together with the position on an edge, or together with the two coordinates of $x$. The polynomials have total degree $3$, $4$ or $5$; there are also two shapes of degree $5$ in which two of the coordinates of $\eta$ have weight $2$. The terms that are omitted in a product and all rounding errors are added to the remainder. Reciprocals and logarithms are computed by their power series around the constant term, and the tails are bounded by geometric series. The logarithm, the exponential function, sine and cosine of constants are computed by series with $12$ additional bits, with errors of at most $2$ to $4$ units.

For (C3) the inequality $v_i\le v_j$ is used in the form $|f_i|^2M_j^2\le|f_j|^2M_i^2$, and similarly for $0$ and $s$. It has to be shown that at every point of the box one of several functions is nonnegative. If a sum $F_0+\sum\mu_kF_k$ with $\mu_k\ge0$ is positive, one of its members is positive. The program chooses the $\mu_k$ such that linear terms cancel, and bounds the resulting polynomial from below. If this does not succeed, it divides the box. For (C5) the window $[-1.44,1.44]^2$ is divided into $64$ squares. For every box of positions and configurations the program shows that one of the conditions for required positions is violated, or that \eqref{eq:C5} holds, or it divides the box. On an interval $[t_0,t_1]$ of scales it uses that the logarithmic term in~\eqref{eq:C5} is decreasing in $t$ and that the gradient is $t\frac{g''}{g'}+\varphi(t)\,2\bar gg'$ with the decreasing function $\varphi(t)=t/(t^2-|g|^2)$.

For the covers the program divides a root box along planes that are not crossed by any leaf until it arrives at a single leaf. For the widths it compares all pairs of leaves of the families A and Q that meet.

The result for the certificate of Theorem~\ref{thm:main} is that all $6092$ leaves pass, with $10\,195\,913$ boxes for the edges and $11\,609\,258$ boxes for (C5). All covers and all widths are correct. The certificate of Theorem~\ref{thm:obt} passes as well.

\subsection{\texttt{landau\_tm}}

This program verifies (C1)--(C5) for the cells and the statement about the empty cells. It was written from the proof and from the description of the file format by an AI session that had seen neither \texttt{landau\_int} nor any other checker for these certificates (see Section~\ref{sec:ai}). It uses double precision arithmetic with bounds for all errors. A value is a polynomial of degree at most two in the variables together with an error radius. For every operation the program adds $10^{-14}$ times the sum of the absolute values of the coefficients that occur; this is about $90$ times the unit roundoff, and the comments in the code show that $24$ times would suffice. The radii are rounded up by the factor $1+10^{-12}$. The logarithm, the exponential function, sine and cosine are not taken from the standard library. They are computed by series whose errors are estimated in the comments of the code. The functions of the pieces are expanded in powers of the displacement from the centre of the box. The coefficients of all poles are first added, so that the cancellation between large terms is preserved.

The condition (C1), and the condition (C2) for $\eta=0$, are verified in exact integer arithmetic. If the computation for (C3) succeeds, no pole touches an edge for any $\eta$, so (C2) holds for all $\eta$. For (C4) the program shows that $|g'|$ has a positive lower bound on the edges and computes the winding number for $\eta=0$ with an error of less than $\pi$ for the total change of the argument. For (C5) it divides the boxes in the variables $x$ and $\eta$. A box is discarded if one of the conditions for required positions fails on the whole box, or if several conditions contradict each other. In the latter case multipliers are found by linear programming, and the resulting inequality is verified separately. The conditions for required positions are relaxed by $10^{-9}$.

All $6092$ leaves and all $44$ leaves pass. The covers and the widths are verified by the separate program \texttt{cover\_check.py} in exact integer arithmetic.

\subsection{Other programs, and what the programs have in common}

The program \texttt{constants\_check.py} verifies the inequalities of Section~\ref{sec:const} in interval arithmetic with $60$ digits. The inequalities for Lemma~\ref{lem:grad} are verified by \texttt{klemma\_check.py} in integer arithmetic and by \texttt{klemma\_check2.py} in floating-point interval arithmetic. The program \texttt{reject.py} shows that damaged certificates are rejected by both checkers.

The two checkers do not share code. They have in common what they take from this paper: the list of required positions, the conditions (C1)--(C5), the table in Lemma~\ref{lem:grad} and the root boxes. They were compiled with the same compiler (Clang, distributed with Zig 0.17.1) and were run on the same computer. After the complete runs, the comments and messages of \texttt{landau\_tm} were translated into English. In \texttt{landau\_int} the treatment of the command line, the final message and the tests of the constants were changed. The functions that verify the cells are the same. \texttt{landau\_int} relies on $64$- and $128$-bit integer arithmetic. \texttt{landau\_tm} relies on the rounding of the elementary operations and of the square root according to IEEE~754.

\subsection{Tests}\label{sec:tests}

The following tests are not part of the proof.
\begin{itemize}
\item \emph{Damaged certificates.} In $13$ cells, coefficients, poles, vertices, boxes, widths or the value of $R$ were changed in $11$ to $13$ ways. The program \texttt{landau\_tm} accepted $49$ of the changed cells. A separate program, which evaluates the conditions at single points, found no violated condition in these $49$ cells. Certificates with a removed leaf or with a reduced width were rejected.
\item \emph{Thresholds.} For $55$ cells the smallest value of the left-hand side of~\eqref{eq:C5} was computed by a separate program, and for $14$ cells the smallest margin in (B). The program \texttt{landau\_tm} was then asked to prove slightly more than the truth. It refused in all $69$ cases.
\item \emph{Required positions.} For each family $3000$ points were chosen, most of them very close to the boundary of the set of required positions, and were followed through $4$ random subdivisions each. The program never discarded a box that contained such a point.
\item \emph{The whole reduction.} $9095$ random configurations of omitted points were followed from the Delaunay triangulation through the chain to a leaf of the certificate. In every case there was a leaf that excludes the configuration. All five families occurred, and the longest chain had $129$ steps.
\item \emph{True densities.} For $46$ cells the lower bounds were compared with the densities of the complements of lattices. No bound exceeded the true value.
\item \emph{Lemma~\ref{lem:grad}} was tested with explicit functions. The most unfavourable one reached $96.7\%$ of the bound.
\item \emph{Theorem~\ref{thm:obt}} was tested with $777$ triangles formed by points of $53$ omitted lattices and with $3068$ univalent polynomials, of which only $10$ satisfied the assumptions. No counterexample was found.
\end{itemize}

\paragraph{Lean.} The following statements have been checked in Lean~4 (version 4.37.1) with Mathlib: Lemma~\ref{lem:move}; the inequality $|\sin\vartheta|\le H/\sqrt{1-H^2}$ for strips; for one step of the chain the statements about the new side $e'$ (the foot lies in its interior, the origin lies strictly on its left, and $h(e')\le h(e)+\xi|\sfr-v|$), but not the condition $|\vartheta|<\frac\pi2$; and the statement about the distance $0.8$ in part~3 of Lemma~\ref{lem:chain}, for a path that turns in one direction by an angle as in (Z10) and whose segments have the distance $0.8$ from the origin. The files use no axioms except \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. All other parts of the proof, in particular Lemmas~\ref{lem:norm}--\ref{lem:grad} and the verification of the cells, have not been formalized.

\section{Relation to earlier work}\label{sec:prior}

The method of comparing the hyperbolic metric with other metrics of negative curvature by means of the maximum principle, also with supporting metrics that change from place to place, is due to Ahlfors~\cite{Ahl}.

The normalization at a point of minimal hyperbolic density, the comparison $\rho(w)\ge1/(d(1-\log d))$ with $d=|w-p|$ for each omitted point $p$ (parts (1), (3) and (4) of Lemma~\ref{lem:norm}), the use of the lifting of the unit disc to the universal covering, and the bound $|c_3|\le\frac1{24}$ in the proof of Lemma~\ref{lem:grad} are due to Gu~\cite{Gu}. Gu combines them with integrals over a circle. According to their descriptions, the bounds of Kawane, Wright, Fonterwastaken, Tiruviluamala and Coleman refine this method. The present proof does not use these integrals.

The idea of localizing the problem to a Delaunay triangle also appears in the research notes of the repository~\cite{FW} (files \texttt{R12\_LOCALIZATION}, \texttt{R12\_STATUS}, \texttt{R16\_STATUS} and \texttt{R17\_STATUS}). These notes also contain the remark that the maximum of finitely many metrics of curvature at most $-4$ may be compared with the hyperbolic metric (\texttt{R16\_STATUS}, Section~3), a comparison on a disc around the point in question with boundary values that come from known lower bounds for the density (\texttt{R17\_STATUS}, Sections~1 and~2), and the plan to divide the local configurations into finitely many cells with a verified comparison function for each cell (\texttt{FINAL\_ROADMAP}, Part~C). We read these notes during this work. They do not derive a new lower bound for $L$ from these ideas; the bound $0.526$ of that repository comes from a refinement of the method of Gu. Bonk and Eremenko~\cite{BE} used decompositions of surfaces into triangles with bounded circumscribed circles together with negative curvature for a different covering problem.

The inequality of Carath\'eodory type for $\omega=(w/r_1)^2\kappa$, the estimate of a gradient by means of Green's identity and a barrier function, Taylor models and interval arithmetic are classical techniques.

In the literature that we have consulted we have not found the following: the criterion for the gradient at the minimum (Lemma~\ref{lem:grad} together with (C5)), the chains of thin triangles (Lemmas~\ref{lem:chain} and~\ref{lem:move}), the reduction to five families (Section~\ref{sec:transfer}), and the use of rational functions whose coefficients depend quadratically on the position of the holes (Section~\ref{sec:cells}).

We mention some further work on this constant. Wikstr\"om~\cite{Wik} uses logarithmic coefficients, moment matrices and linear programming. The bound of~\cite{TM} applies Harnack's inequality for a half-plane to the certificate of Wikstr\"om, and Uyar~\cite{Uya} also improves the estimates of Wikstr\"om. Hacker~\cite{Hac} approximates $L$ by minima over finite configurations of omitted points. Ma~\cite{Ma} announces a reduction of Rademacher's conjecture to finite defects of the hexagonal lattice, a local stability result for small defects, and the lower bound $0.516176$. Baernstein and Vinson~\cite{BV} proved that among the lattices whose complement has inradius $1$ the hexagonal lattice, with the image of the origin at a centre of the complement, is a strict local maximum of $|f'(0)|$ for holomorphic maps $f$ of the disc into the complement (we know this paper only from its description in~\cite{Er}). The hyperbolic metric of the complement of a rectangular lattice, and of related sets, was studied in~\cite{BEFS} and~\cite{Er}. We do not use these results. Of \cite{TM,Uya,Kaw,Wri,TirB,Tir,Col,Hac,Ma} we have read only parts, mainly abstracts, introductory files and descriptions. The author's paper on Bloch's constant~\cite{Bloch} uses a different method.

\section{Limits of the method}\label{sec:limits}

The numbers in this section come from floating-point computations and are not proved. For the configuration that belongs to~\eqref{eq:rad}, where the omitted points are the vertices of a tiling by equilateral triangles, we considered the centre of a triangle and used only the $n$ nearest omitted points and the inequality $u\ge0$, with functions of the form~\eqref{eq:gq}. The comparison is no longer sufficient if $R/2$ is larger than about $0.5408$, $0.5416$, $0.5420$, $0.5423$ and $0.5427$ for $n=3,4,5,6$ and $12$. If only the three vertices of the central triangle are used, the most unfavourable triangle has the angles $68^\circ$, $56^\circ$, $56^\circ$, and the limit is about $0.5400$. A slightly better bound, up to about $0.540$, seems possible with a fourth point for triangles of this kind and with more computing time. The conjectured value would require a comparison that is sharp for the whole configuration of omitted points, and we do not know how to do this.

\section{Use of AI and the role of the author}\label{sec:ai}

\paragraph{What was done by AI.} The method, the proof, the certificates, the programs, the formalization, the tests and the text of this paper were produced by the AI system Claude Opus 5.6 (Anthropic), used through Claude Code from 23 to 27 December 2026. The work was divided among several sessions. A session is a separate conversation with the AI system. It knows the work of the other sessions only from files and from the messages that it receives. One session developed the method and wrote the proof, the certificates and the program \texttt{landau\_int}. It also wrote a further checker, which shares parts of its code with \texttt{landau\_int} and is not part of the archive. A separate session derived all steps of the proof again, wrote the program \texttt{landau\_tm} before it looked at the other checkers, ran it on the complete certificates, made the tests of Section~\ref{sec:tests}, formalized the statements named there, and compared the statements about earlier work with the sources. It found no gap that affects the theorems. It found that four small steps were missing or not precise: the agreement of the signs in (Q4), the definition of a strip if the two lines intersect, the fact that a replaced side differs from the opposite side, and the second inequality in (Z10), which had not been listed and verified. It also found formulas and statements that were ambiguous or wrong in the earlier description, for example about the independence of the first two checkers, and places where the shares of others were not described completely. All this is corrected here. A third session coordinated the work, wrote this text and prepared the programs for publication. A fourth session, which had taken no part in the earlier work, read this text alone and derived its steps again, wrote programs from the paper alone and applied them to $18$ cells and to $24\,000$ random configurations, compared the text and the programs with the versions that had been verified before, ran the programs of the archive on samples, and compared the statements about earlier work with the sources. It found no error in the proof. It found that \texttt{landau\_int} reported success without checking any cell if the number of threads was missing, that three lower bounds of other authors were missing in Table~\ref{tab:bounds}, and several statements, mainly about earlier work and about the tests, that were wrong or could be misunderstood. All this has been corrected.

\paragraph{What was done by the author.} The author initiated the project of attacking open problems with AI. The author started the research session, the verification session and the session that checked this text on a personal computer (the instructions for these sessions were drafted by the AI system). When a proof of the bound $0.5365$ had been completed, the author asked the research session to go further, with the exact value of $L$ as the goal. The author decided how the computing power was divided among several projects, asked how far the method can go, decided, on the recommendation of the AI system, to add Theorem~\ref{thm:obt} and not to attempt $0.540$, approved the long computation of the verification, asked that Lean be used in the verification where it is needed or recommended, agreed to the proposal of the AI system to write this paper and decided to publish it.

\paragraph{Limits.} The author has no mathematical training beyond school level and did not check the mathematical argument personally. The claim that the theorems are correct rests on the written proof and on the programs, which anyone can read and run. The proof and its verification were produced by the same AI model, so errors that this model tends to overlook could have remained undetected. No mathematician has reviewed the paper so far. Comments and corrections are welcome. Questions about the mathematics will be answered with the help of an AI system.

An AI system cannot take responsibility for a publication and is therefore not listed as an author.

\end{document}